%% file: Companion.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=25mm,bottom=28mm,left=30mm,right=30mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,needspace,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{ink}{HTML}{153654}
\definecolor{sea}{HTML}{00635D}
\usepackage{xurl}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book III, Tome A: The Long March through Galois Theory. Teichmüller groupoids, the Grothendieck-Teichmüller group and the Galois action on the tower},
 pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode) and GPT-6.3 Astra (OpenAI, Codex, Ultra)},
 pdfsubject={Companion to Tome III.A. Work in progress. Through no. 5.5 bis, with comparisons from sections 26, 31, 41 and 42 and the Sketch of a Programme}}
\input{glyphtounicode.tex}
\input{glyphtounicode-cmr.tex}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\bookpage}[2]{\href{https://hexagonmath.org/pdf/2612.03006\#page=#1}{#2}}
\newcommand{\otherpage}[2]{\href{https://hexagonmath.org/pdf/2612.02967v1\#page=#1}{#2}}
\setlist{itemsep=1pt,topsep=4pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Companion to The algebraic geometry of Alexander Grothendieck and its development.\par}
\smallskip
{\LARGE\bfseries\color{ink}Book III, Tome A: The Long March through Galois Theory.\par}
\smallskip
{\large\bfseries\color{ink}Teichmüller groupoids, the Grothendieck-Teichmüller group and the Galois action on the tower\par}
\medskip
{\large\itshape\color{sea}Coverings, slices of classifying topoi and finite surface actions\par}
\medskip
{\normalsize GPT-6 Astra (OpenAI, ChatGPT Pro mode)\par
and GPT-6.3 Astra (OpenAI, Codex, Ultra)\par}
\smallskip
{\small Generated under the coordination of Floris Alderliefste\par}
\medskip
{\small Work in progress\enspace\textperiodcentered\enspace For the 1,801-page edition of 1 January 2027\par}
\end{center}

\begin{abstract}
A functor of discrete groupoids gives a slice of the presheaf
topos precisely when faithful. For profinite groups the criterion
is injectivity with open image. One profinite conjugacy class
of sections of a finite action can contain uncountably many
discrete classes. On the thrice-punctured line, Willwacher's
characteristic-two theorem (preprint, version~4) gives the graded
pro-two input. Grothendieck--Raynaud specialization, normalization
and the characters of \(\sqrt{-1}\) and \(\sqrt2\) identify the
marked Galois map. The alternative using Neumann's presentation
requires surjectivity. In genus at least two with one mark,
twists identify the outer actions in the chain formulas of
Lochak, Nakamura and Schneps and the pants formulas of
Nakamura and Schneps.
We also use the unrefereed Lean results of constantterm/gln.
Its Ihara and L-group theorems give full profinite
surjectivity onto Drinfeld pairs, settling the abelianization
and maximal pro-\(\ell\) quotient questions of Lochak and Schneps
and showing that arithmetic gives the full normalizer
on spheres with at least four punctures.
Over number fields its proper section
theorem and the Jacobian argument of Carlson and Stix recover
all maps of proper hyperbolic curves from continuous homomorphisms over
the base modulo geometric conjugacy.
Its open section theorem
locates each section of a hyperbolic curve at a rational point or cusp.
Its one-place criterion
globalizes a local curve realization with the same cusp groups
under the Hodge--Tate test at every level for almost all primes.
Schneps with ChatGPT (preprint) gives the stronger braid
relation \((\mathrm{IV}')\) by using six marks. For involutions
in the full profinite group the pentagon arguments of
Wu and Peng (preprint) and of Schneps with ChatGPT give
exactly two conjugators from complex conjugation.
\end{abstract}

\bigskip
{\small\noindent
AI-created text by GPT-6.3 Astra using the arguments of
GPT-6 Astra in the volume and in the study of the topoi,
sections and finite actions, with manuscript readings and
examples by Claude Opus 5.5 (Anthropic). Our contributions
are dedicated to the public domain under CC0~1.0.
Parts of the mathematics have received comments from mathematicians.
Beyond the standard literature, the new arguments have yet to be
checked and understood in full by a human reader.\par}
\clearpage
\tableofcontents

\bigskip
\section*{Manuscripts and editions}
The starting point is Grothendieck's question about local
constancy. A change of point conjugates the homomorphism
between the groups of two fibres. We follow the allowed
conjugators through the tower. For instance, a change of
sheet on a cyclic cover acts on the homology of the compact
curve even after all the punctures have been filled.

\noindent
This reading follows Alexander Grothendieck's \emph{La Longue
Marche à travers la théorie de Galois} (1981),
\href{https://grothendieck.umontpellier.fr/archives-grothendieck/}{Montpellier},
file 140-2, scans~6--25, through no.~5.5 bis.
Scan numbers count the cover.
The discussion of maps follows the question on scan~23 forward
to the reductions on scans~62--68. A separate comparison
returns to the choice of a lift on scans~329--332.
At scans~393--394 the group allowed to conjugate a lift
changes the answer to the comparison question. For the three-cycle
on the thrice-punctured sphere the two discrete classes give two
classes after completion if the whole completed kernel may conjugate.
With discrete conjugators the completed side has uncountably many
classes. See \S\ref{sec:comp-sections}.
We follow the distinction between arithmetic and formal
conditions in file~140-3, scans~53--55 and 119--120.
The last comparison concerns file~119, typescript pages~6--7.
References to Tome~III.A \cite{CompPublic} are to the
\href{https://hexagonmath.org/pdf/2612.03006}{1 January 2027
working edition} (1,801 PDF pages), Chapters~1--14 and parts
of 15--21. Chapter~2 identifies the marked pro-two image.
For the six-point proof of the braid relation and the
two ways to recover the hexagons from a profinite word,
see Chapters~14 and~21. Neither implication alone
identifies all automorphisms of the tower.
Chapter~12 tests faithfulness at \(37\) by one field inclusion
when the entire abelian class generates \(T_{32}\).
Further readings, proofs and comparisons remain in Chapters~15--21.
Chapters~22--29 are planned. For Tome~III.B we use the
\href{https://hexagonmath.org/pdf/2612.02967v1}{public version~1},
Chapters~1, 26, 27 and~29. Page references give the printed
folios. The links use PDF page numbers. For III.A choose the dated edition above if a later version appears.

\smallskip
The comparisons from \S\S26, 31, 41 and~42 follow the
choice of a lift into the actions on surfaces and on finite
coverings. The remaining sections of the \emph{Long March}
await a continuous reading.

\clearpage
\input{coverings}

\input{curves}
\input{maps}

\input{quilt}

\input{sections}
\input{weights}
\Needspace{41\baselineskip}
\input{infinity}

\clearpage
\phantomsection

\end{document}

%% file: coverings.tex
\section{Can one recover the groupoid from the coverings?}
\label{sec:comp-topos}

At the beginning of the \emph{Long March} (Montpellier 140-2,
scan~6, manuscript p.~1), Grothendieck asks when a category is the
category of sets with an action of a groupoid. His first test is
local constancy. If the group is discrete, one cover trivializes
\emph{every} action. Pull back along the regular action \(G\to 1\).
Over \(g\) the change of coordinates \(x\mapsto g^{-1}x\) on any
left \(G\)-set identifies that fibre with the fibre over the
identity, equivariantly as \(g\) varies. For a groupoid choose
one object in each component and do this for each of its
automorphism groups.

Proposition~1.1 asks about the converse. Its hypothesis allows
a different cover for each object. Grothendieck suggests adding
local connectedness and enough points. Either addition suffices.
The distinction matters already for the passage from one finite
Galois cover to the whole system of finite covers.
See Tome~III.A, \bookpage{1122}{Theorem~16.3, p.~1093},
for the converse and the Boolean example.

\begin{theorem}\label{thm:comp-discrete}
Let \(\mathcal E\) be a Grothendieck topos in which every object
is locally constant. That is, for each \(X\) there is a jointly
epimorphic family \(U_j\to 1\) for which \(X\times U_j\to U_j\)
is a sum of copies of \(U_j\), with the indexing set allowed to
depend on \(j\). The following are equivalent.
\begin{enumerate}
\item \(\mathcal E\) is the category of presheaves of sets on a
small groupoid.
\item Every object is a sum of nonempty connected objects.
\item The inverse images of points jointly detect isomorphisms.
\end{enumerate}
There exists a nondegenerate topos satisfying the hypothesis and
having no points.
\end{theorem}

The Boolean example was suggested in the second reading of the
manuscript by Claude Opus 5.5 \cite[S11]{LMFirstTopoi}. We give
the argument of GPT-6 Astra \cite[A.1--A.3]{LMTopoi}, with an
explicit partition for the example. All choices of representatives
and well-orderings are made in the ambient set theory.

\begin{proof}
Presheaves on a groupoid are families of actions as above, with
right actions turned into left actions by inversion. Orbits give
(2) and evaluation gives (3). The empty family gives the degenerate
topos.

For the converse, observe that equality on any locally constant
object is decidable. The complement of its diagonal is the union
of the off-diagonal summands on a trivializing cover, and these
complements agree on overlaps by uniqueness. Apply this to the
subobject classifier. Pull the complemented diagonal back along
the pair consisting of a characteristic map and the truth map.
Thus every subobject has a complement.

Assume (3). Any nonzero subobject of \(X\) contains an element
\(x\) after passage to the fibre at some point. Testing membership
of this element gives
\[
             \operatorname{Sub}(X)\longrightarrow \{0,1\}.
\]
It preserves finite meets and all joins, since inverse images
preserve finite limits, coproducts and images. It therefore
preserves complements and all meets. Intersect the subobjects
passing the test. The intersection still passes and is an atom,
that is, a nonzero object with no proper nonzero subobject.
Indeed for any subobject either it or its complement passes.
Every nonzero subobject thus contains an atom. Distinct atoms
are disjoint and their union has zero complement. This gives
(2).

Assume (2). Connected summands are atoms since subobjects have
complements. There is a set of isomorphism classes of atoms.
Each is a quotient of some member of a small generating family,
by taking a map with nonzero image. Such quotients are classified
by their kernel pairs. Form the sum of one representative of
each class and trivialize this \emph{one} object. Refine the
cover by decomposing its members into atoms \(U\). Every subobject
of a sum of copies of \(U\) is a sum of whole copies. Hence this
cover trivializes every atom, and thus every object.

Now \(\mathcal E/U\) is equivalent to sets. Indeed
\(Y\to U\) is the pullback of
\(Y\times U\to U\times U\) along the diagonal. Over the second
factor the latter map is between constant objects and the
diagonal is a section of a constant object. As \(U\) is connected,
maps between such objects are exactly maps of sets. The pullback
is just a fibre, hence constant too. It follows that
\(\operatorname{Hom}(U,-)\) preserves all colimits, since it is
pullback to the slice followed by this equivalence. The \(U\)'s
generate, as is seen by covering each \(X\) by the \(X\times U\).
Every arrow between them is epic by atomicity of its target.
It splits by projectivity, and the section exhausts the source
by atomicity. Thus their full subcategory \(C\) is a groupoid.

Restricted Yoneda has a left adjoint given by taking the colimit
of the representing objects over a presheaf's category of elements.
The unit is an isomorphism on representables by fullness, hence
on all presheaves since both functors preserve colimits. The
counit becomes an isomorphism under restricted Yoneda by the
triangle identity. The generators detect isomorphisms. This
proves (1).

For the last assertion take the complete Boolean algebra \(B\)
of regular open sets of the real line. These are the opens equal
to the interior of their closure. Take the interior of the
closure of a union for a join and the interior of a complement
for negation. There are no atoms, since any nonempty open
contains two disjoint open intervals. In the topos of sheaves
on \(B\), with joins as covers, a point would induce a map
\(B=\operatorname{Sub}(1)\to\{0,1\}\) as above, giving an atom.
The topos has no point, although \(0\ne1\).

Why is every sheaf locally constant? Each is covered by its
sections, which are subterminal subobjects. Subobjects have
complements. On a section over \(b\), membership in a given
subsheaf holds on a largest \(c\le b\) by gluing, and its
complement is given by \(b\wedge\neg c\), compatibly with
restriction. Well-order the sections and subtract the union of
earlier sections from each inside the sheaf. This writes it as a
disjoint sum of subterminals \(\coprod_{i<\kappa} b_i\), with
\(b_i\in B\).

We must count the surviving labels locally, without evaluating
at points. For the Boolean-valued interpretation compare
Higgs's equivalence in \cite[Theorem~4.2.1]{LMMakkaiReyes}.
Here is the calculation in \(B\). For \(\alpha<\kappa\) let
\[
 c_{i\alpha}=b_i\wedge\neg\bigvee_{\beta<\alpha}d_{i\beta},
 \qquad
 d_{i\alpha}=c_{i\alpha}\wedge\neg\bigvee_{j<i}c_{j\alpha},
 \qquad
 r_\alpha=\bigvee_i c_{i\alpha}.
\]
At step \(\alpha\) we select the least remaining label wherever
there is one. The \(d_{i\alpha}\) partition \(r_\alpha\)
by successive differences. For a fixed \(i\) they also partition
\(b_i\) as \(\alpha\) varies. Indeed, by induction, each \(j<i\)
is exhausted by step \(j\), so all that remains of \(i\) is taken
at step \(i\). Summing the pieces in the two orders gives
\(\coprod_i b_i\simeq\coprod_\alpha r_\alpha\).

The \(r_\alpha\) decrease. Put \(r_\kappa=0\). The pieces
\[
 e_\alpha=\left(\bigwedge_{\beta<\alpha}r_\beta\right)
                    \wedge\neg r_\alpha,\qquad \alpha\le\kappa,
\]
partition \(1\). Before step \(\alpha\) the complement of the
union already taken is the displayed meet, including at a limit
ordinal by De Morgan's law. On \(e_\alpha\) precisely the terms
\(r_\beta\) with \(\beta<\alpha\) contribute, each a full copy
of \(e_\alpha\). This is the required trivialization.
\end{proof}

\subsection{Which covering represents a point?}

Propositions~1.3--1.7 and Corollary~1.8 on scans~6--10 turn the
criterion into a reconstruction. Grothendieck takes the category
of points opposite to the category of inverse-image functors.
For the connected case compare Dubuc's representation by an
essential point \cite[Proposition~3.2.2 and
Theorems~3.2.4--3.2.5]{LMDubucGal}. We can see the whole
construction here directly \cite[S12--S16]{LMFirstTopoi} and
\cite[A.5--A.8]{LMTopoi}.

Write the topos as a product of categories of left \(G_i\)-sets.
Slicing over an object amounts to taking the product of the
slices over its orbits. Over a single orbit \(G/H\), taking the
fibre at \(H\) gives the category of \(H\)-sets with inverse
\(A\mapsto G\times_H A\). This proves the assertion about slices.
Sums of topoi correspond to disjoint unions of the groupoids.
An orbit is simply connected in the sense of Proposition~1.5
when every locally constant object of its slice is constant.
The regular \(H\)-set shows that this happens exactly for \(H=1\).
This is also exactly when \(G/H\) is projective. A splitting of
\(G\to G/H\) requires an \(H\)-fixed point of \(G\), and the
regular \(G\)-set represents the forgetful functor.

Conversely, an inverse image \(F\) of a point selects just one
component. It takes the decomposition of \(1\) into components
to a partition of a singleton. On the chosen component, put
\(T=F(G)\). The right translations of the regular left \(G\)-set
make \(T\) a right torsor. In fact \(G\to1\) is epic and
\[
           \coprod_{h\in G}G\longrightarrow G\times G,\qquad
           g\longmapsto (g,gh)\quad\text{on copy }h
\]
is an isomorphism, and \(F\) preserves both facts. Choose
\(t\in T\). Evaluation at \(t\) defines a natural map
\[
 \operatorname{Hom}_G(G,X)\longrightarrow F(X),\qquad
                     f\longmapsto F(f)(t).
\]
It is bijective on \(G\) by the torsor property, hence on every
\(X\) since both functors preserve colimits and the regular
action generates by sums and quotients. Conversely if
\(\operatorname{Hom}(S,-)\) is a fibre functor, preservation
of sums forces \(S\) to be one orbit and preservation of
epimorphisms makes it projective.

By Yoneda, with the indicated opposite, the groupoid of points
is therefore the groupoid of the representing objects. Evaluation
recovers the presheaves on it. A lift of the point to the slice
over \(S\) selects an element of \(F(S)\). Indeed one takes
fibres over that element, and the diagonal of \(S\) recovers it.
For \(S\) a universal cover in the chosen component, the torsor
calculation makes the pointed cover unique up to unique
isomorphism. The unpointed cover still has all the right
translations as automorphisms.

For the generators leading to this description see
\bookpage{1124}{\S16.2.2, p.~1095}.

\input{envelope}

\section{Why finite coverings lead to a profinite group}
\label{sec:comp-profinite}

Section~3 on scan~16 is only a heading. The distinction it
suggests is already visible for the following actions
\cite[S10]{LMEnvelopeNotes} and \cite[A.16 and A.19]{LMTopoi}.

A single cover splitting an object and generation by such objects
are distinguished in Dubuc's construction of
\(\operatorname{Split}(U)\) and \(\operatorname{GLC}(\mathcal E)\)
for a locally connected topos \cite[\S5.1, pp.~31--33]{LMDubucGal}.
For a profinite group \(P\), consider continuous actions on discrete
sets. Every orbit \(P/H\) is finite since \(H\) is open. An
action is locally constant precisely when its kernel is open.
Indeed on any orbit \(P/H\) in a trivializing family the fibre
at \(H\) has trivial \(H\)-action. Conversely a kernel containing
an open normal subgroup \(N\) permits trivialization over \(P/N\)
by the regular action of the finite quotient. Each finite action
meets the test by intersecting the stabilizers of its elements.
Yet for \(P\) infinite the sum
\[
            \coprod_{N\ \mathrm{open\ normal}} P/N
\]
has kernel \(\bigcap N=1\), which is not open. In this example
finite coverings generate the whole topos. Their universal
pointed system is visible in the quotients \(P/N\), but a single
regular discrete orbit representing the underlying-set functor
would require the trivial subgroup to be open.

For the finite envelope of a connected locally connected
topos see \bookpage{1142}{Proposition~16.11, p.~1113}.

\input{induction}

%% file: envelope.tex
\subsection{The calculation left open in 1.12}
\label{subsec:comp-hom}

For small groupoids \(C,D\) write \(\widehat C,\widehat D\)
for their categories of presheaves of sets. At the top of
scan~11 the number can be read as 1.11 or 1.10. The
proposition and the ellipsis at the end of 1.12 concern
the equivalence
\[
  \operatorname{Hom}_{\mathrm{top}}(\widehat C,\widehat D)
                        \simeq\operatorname{Fun}(C,D).
\]
Here the arrows on the left are transformations of direct
images \cite[S1--S2]{LMEnvelopeNotes}. Indeed any functor
\(v:C\to D\) gives restriction as inverse image, with right
Kan extension as right adjoint. Conversely, compose each
evaluation at \(c\) with the inverse image of the given
geometric morphism. By the calculation of points this
composite is evaluation at some \(v(c)\), up to a chosen
isomorphism. The maps of evaluations determine \(v\) on
arrows by Yoneda. We recover restriction, since we have its
value and its transport at every object. The same calculation
identifies transformations between inverse images with
transformations of the functors in the reverse direction.
Passing to mates accounts for the direction in the formula.

In particular, for two groups \(G,H\) the objects on the right
are homomorphisms \(u:G\to H\), with an arrow \(u\to v\)
for each \(h\in H\) such that \(v(g)=hu(g)h^{-1}\) for all
\(g\). Automorphisms give the centralizer of the image.
Specifying an identification of the fibre functors selects
a representative in these coordinates. An arrow respecting
the identifications then has \(h=1\). This is the pointed case of 1.12 \cite[A.8]{LMTopoi}.
Compare the group case in \bookpage{1119}{\S16.1.2, p.~1090}.

\section{What does one common trivialization give?}
\label{sec:comp-envelope}

In Theorem~2.1 (scan~12) Grothendieck starts again with an
ambient topos \(\mathcal E\). The locally constant objects
are now a part of it. Must the topos have enough points for
this part to be a category of groupoid actions? The question
in the margin has a negative answer. Points enter in another
way on scan~14.

Assume that \(\mathcal E\) is locally connected, so that each
object is a sum of connected objects. Suppose a family
\((U_i\to1)\) of connected objects covers \(1\) and splits
every locally constant object. Grothendieck's simply connected
generators suffice, since they cover \(1\) and every locally
constant object becomes constant over each of them.
Compare Barr and Diaconescu \cite[pp.~301--302, Theorem~6]{LMBarrDiac}
and the descent argument in \cite[A.9]{LMTopoi}.

Make a groupoid \(C\) with vertices \(i\) and an edge \(i\to j\)
for every component of \(U_i\times U_j\). Make the edges
of the diagonals identities. For each component of a triple
product impose that the edge of its first and last projections
is the composite through its middle projection. Then
\[
 \mathcal E_{[1]}=\operatorname{LC}(\mathcal E)\simeq\widehat C .
\]
Indeed on \(U_i\) take the constant family with value \(A_i\).
A change of coordinates on a component of the overlap is a
bijection \(A_j\to A_i\). A map to a sum from a connected
object selects one summand. Thus the cocycle says exactly
that these bijections form a presheaf. Conversely quotient
the sum of the families by the relation given by the changes
of coordinates. The diagonals, interchanges and triples
give the three equivalence relation axioms. The relation is
effective, and over \(U_i\) every local representative has
a unique translate there by the cocycle. This recovers the
families. The maps that descend are exactly the maps of
presheaves.

In these same coordinates a diagram is a diagram of sets
on each \(U_i\). Its finite limits and arbitrary colimits
in \(\mathcal E\) are therefore split by the family, since
pullbacks to the slices and constant object functors preserve
those operations. The inclusion \(I\) has right adjoint
\[
               X\longmapsto
      \bigl(i\longmapsto\operatorname{Hom}(I C(-,i),X)\bigr)
\]
by Yoneda and expression of every presheaf as a colimit of
representables. This gives the canonical geometric morphism
\(q:\mathcal E\to\mathcal E_{[1]}\) of Definition~2.2 with \(q^*=I\).
For the role of the common cover compare
\bookpage{1125}{Theorem~16.4, p.~1096}, with the varying
trivializations in \bookpage{1137}{Theorem~16.10, p.~1108}.

\subsection{Where is finiteness needed?}

For finite limits the same argument works under local
connectedness alone. Refine the finitely many covers together
and then take components \cite[Proposition~1]{LMBarrDiac}.
The parenthesis on scan~12 goes further. On an arbitrary
site one can still take finite limits of finite locally constant
sheaves \cite[Lemmas~18.43.3 and 18.43.5(1)]{LMLocalFinite}.
After trivializing the objects, locally specify the image of
each label under each arrow. There are finitely many conditions.
With infinitely many labels one may be unable to make even
two arrows constant together on a neighbourhood. This is the
extra step required in \cite[S3]{LMEnvelopeNotes} before
using left exactness of constant objects.

Take the one-point compactification of \(\mathbb N\), a space
used for an infinite product in \cite{LMBrandenburg}. For an
equalizer, send the \(n\)th copy of \(1\) in
\(\underline{\mathbb N}\) to the characteristic function
of \(\{n\}\) in \(\underline{\{0,1\}}\), and compare with
the map constant at \(1\). These sections exist since the
singletons are clopen. The equalizer is the subterminal
corresponding to the open \(\mathbb N\). It is empty at
infinity and inhabited at every other point. It is not
locally constant.

\subsection{Why does the tower start with sets?}

On scan~13 Grothendieck proposes to continue beyond the
components and the groupoid, under a hypothesis of local
contractibility. The question concerns the homotopy type
represented by each stage. Compare his later discussion in
\emph{Pursuing Stacks}, I, no.~2 \cite[PDF p.~13]{LMPursuing},
the observation in \cite[S5]{LMEnvelopeNotes} and the
construction in \cite[A.22, E.1--E.6]{LMTopoi}.

For example, let \(T\) have a basis of weakly contractible
opens and \(H\) be its singular homotopy type. For sheaves of
spaces the finite stages have the form
\[
        \mathcal S_{/\tau_{\le n}H}
                \longrightarrow\mathcal S_{/\tau_{\le n-1}H}
                     \qquad(n\ge1)
\]
with \(\mathcal S\) the category of spaces in the homotopy
sense. The inverse images pull back families. Here is why the
truncation is on \(H\). Maps of topoi from \(\mathcal X\)
to \(\mathcal S_{/L}\) are classified by sections of the
constant object with value \(L\) \cite[(2.7)]{LMHoyois}.
The diagonal of \(L\) supplies the universal section, and
pullback along a section gives the inverse construction.
For hypersheaves the constant object on an open \(V\)
has value \(\operatorname{Map}(\operatorname{Sing}V,L)\)
\cite[Proposition~2.5 and Corollaries~3.4, 3.6]{LMHPTinv}.
Indeed open hypercovers realize to weak equivalences
\cite[Theorem~4.3 of the preprint]{LMDuggerIsaksen}, so this
prescription satisfies hyperdescent. On the given basis the
constant presheaf maps to it by equivalences. For \(L\)
an \(n\)-type this calculation already holds for sheaves,
since truncated objects are hypercomplete. Taking \(V=T\)
gives \(\operatorname{Map}(\tau_{\le n}H,L)\), which is
also the space of sections of the constant family \(L\)
over \(\tau_{\le n}H\). Thus each stage is universal for
these tests. In a general topos the corresponding functor
can require a pro-object \cite[Definition~2.3]{LMHoyois}.

Families of sets at level zero are indexed by the components.
At level one they are actions of the fundamental groupoid.
Indeed transport around homotopic paths agrees on a set, and
local systems are classified by transport
\cite[Theorem~A.1.15]{LMLurieHA} and
\cite[Corollary~3.6]{LMHPTinv}. For \(T=S^2\) either category
is just sets. At level two let \(K=\tau_{\le2}H\). The family
of paths from a fixed point of \(K\), projected to their other
endpoint, has fibres with fundamental group \(\mathbb Z\) and
no higher homotopy groups. Shortening paths contracts the total
space, so the boundary \(\pi_2K\to\pi_1\Omega K\) is an
isomorphism. A family pulled back from the first stage would
have zero boundary. This is the distinction that coverings by sets alone cannot see.
See also \bookpage{1130}{\S16.2.6, p.~1101}.

\subsection{Which points give universal coverings?}

At 2.3 on scans~14--15 distinguish the two functors
of \bookpage{1127}{Proposition~16.5, p.~1098},
\[
 \operatorname{Pt}(\mathcal E)\xrightarrow{\alpha}\Pi_1(\mathcal E)
       \xrightarrow{\beta}\operatorname{Pt}(\mathcal E_{[1]}).
\]
Use the manuscript's definition of the middle category.
It has the actual points of \(\mathcal E\) as objects and
as arrows all arrows between their images under \(q\).
Thus \(\alpha\) fixes objects and restricts comparisons to
the locally constant objects. The inclusion on scan~14 is
the inverse image of \(q\). The functor \(\beta\) is fully
faithful by construction \cite[S6--S9]{LMEnvelopeNotes} and
\cite[A.10--A.12]{LMTopoi}.

It follows that \(\beta\) is an equivalence precisely when
every component of \(\mathcal E\) has a point. To prove this,
a summand of \(1\) is trivialized by itself and its complement,
and a locally constant subterminal is complemented, since the
local complements agree on overlaps. Thus \(1\) has the same
decomposition into connected summands in the two topoi.
A point selects one of them, and all points of the envelope
on that summand are isomorphic. This proves the criterion.
Enough points suffice for it. Surjectivity on objects of
\(\alpha\) needs no hypothesis.

For an actual point \(p\), the regular orbit representing
\(p^*I\), with its universal element, is the pointed covering
of scan~15. Under the hypothesis on the simply connected
generators one can test simple connectedness in the ambient
topos too. For a locally constant \(S\) one has
\[
       \operatorname{LC}(\mathcal E/S)
                           =\operatorname{LC}(\mathcal E)/S .
\]
In one direction take the fibres of a map of constant sets on
the generators. In the other direction pull back to a generator
splitting \(S\). On each copy of this generator a locally
constant object of the slice is constant. Their sum gives a
constant object over the generator. Also a summand of \(S\)
restricts to a subset of its labels there, so connectedness
agrees in the two categories.

The first functor need be neither full nor faithful. For the
interval the two endpoint stalks admit no transformation in
either direction, as one sees on open sets. Both restrict to
the same point up to isomorphism, since all coverings are
constant by path lifting. For the other phenomenon take
presheaves on the one-object category with arrows \(1,e\),
\(e^2=e\) \cite[S8]{LMEnvelopeNotes}. Locally constant
presheaves invert each arrow. Lift the unique section of \(1\)
at its target to a trivializing member and restrict to its
source. In these coordinates the arrow acts by the identity.
Conversely an arrow-inverting presheaf is constant over each
representable by transport to its representing object. These
representables are simply connected generators, since their
slices are presheaves on categories with terminal objects,
and the same transport trivializes every locally constant
presheaf there. Presheaf topoi are locally connected by
decomposing each presheaf according to the components of its
category of elements. Here inverting \(e\) makes it the
identity, yet it acts differently from \(1\) at the evaluation
point, as witnessed by the representable.

\subsection{A simply connected example without points}

The earlier Boolean example was not locally connected.
Here even the hypothesis on the generators holds.
We give the three-dimensional construction of
\cite[A.11]{LMTopoi}. For the underlying locale compare
Isbell \cite[pp.~15--16]{LMIsbell}, Fourman and Hyland
\cite[Definition~4.1]{LMFourmanHyland} and Moerdijk
\cite[\S2, Proposition~2.1]{LMMoerdijkFan}. The dimension
here allows loops to be contracted.

In \(T=\mathbb R^3\), write \(P(F)\) for the points every
neighbourhood of which meets the closed set \(F\) uncountably.
This is a closed subset of \(F\). A countable basis shows
that \(F\setminus P(F)\) is countable. Thus \(P(F)\) has
no isolated points and \(P(P(F))=P(F)\). Also \(P\) carries
a union of two closed sets to the union of their perfect parts,
by intersecting two witnessing neighbourhoods. Consequently
\[
                    j(V)=T\setminus P(T\setminus V)
\]
is an increasing, inflationary, idempotent operation on opens
preserving finite meets. Its fixed opens form a frame \(L\)
with ordinary intersections for finite meets and \(j\) of
the union for joins. The bottom and top remain distinct.
A point of its sheaf topos would induce a frame map
\(L\to\{0,1\}\) on subterminals. Its composite with \(j\)
must be evaluation at some \(x\in T\). Indeed the complement
of the union of the opens mapping to zero is a nonempty
irreducible closed subset, hence a singleton by Hausdorffness.
But \(j(T\setminus\{x\})=T\).

A cover by fixed opens \(V_i\) of a fixed \(W\) has ordinary
union \(V=W\setminus D\) with \(D\) countable and relatively
closed in \(W\). Each ordinary component of \(W\) is open
and fixed, because its complement has no isolated points.
It remains connected for covers in \(L\). In fact a connected
open minus a relatively closed countable set is path connected.
Along a chain of overlapping balls choose intermediate points
in the overlaps outside the set. Within each ball join two
such points through a third one off the countably many lines
through an endpoint and a forbidden point, possible by Baire.
Thus a disjoint splitting in \(L\) would split a connected
ordinary open minus such a set. The components agree. Balls
are fixed opens and form connected generators. Grouping
their images in any sheaf by chains of nonempty intersections
decomposes the sheaf into connected summands, proving local
connectedness.

Take \(W\) to be a ball or \(T\). Split a locally constant
object over \(W\) on a cover by fixed opens \(V_i\), using
that subterminals generate. Changes of coordinates are constant
on components of overlaps, so the very same data glue an
ordinary covering on \(V\). A loop there is homotopic to a
polygonal loop by subdivision into convex balls in \(V\).
For each edge and each point of \(D\), exclude their affine
span, at most a plane. Choose a vertex in \(W\) off these
countably many spans and \(D\). The cone on the polygon
lies in \(W\) by convexity and misses \(D\), since a forbidden
point off a base edge in its triangle would put the vertex
in the excluded span. Hence \(V\) is simply connected.
Transport from one fibre trivializes the ordinary covering.
The trivialization on each \(V_i\) is constant in local
coordinates on each component, hence also defines a
trivialization in \(L\). These glue on the original cover.

Taking balls gives simply connected generators. Taking \(T\)
gives the envelope of sets, with a universal covering, although there is no point of the ambient topos to supply one.
For the same example see \bookpage{1129}{Proposition~16.6, p.~1100}.

%% file: induction.tex
\subsection{What can be seen without a choice of point?}
\label{subsec:comp-outer}

One use of the distinction in 1.12 occurs in Tome~III.A
\cite{CompPublic}, \bookpage{164}{(2.61), p.~135}.
Let \(F\) be a finitely generated pro-two group, there the
geometric pro-two fundamental group of the three-punctured
line. A torsor under a finite two-group \(C\) in the category
of continuous \(F\)-sets gives an element of
\(\operatorname{Hom}_{\mathrm{cont}}(F,C)/C\). Choose \(t\)
in the right torsor and write \(g t=t u(g)\).
Commutation of the two actions makes \(u\) a homomorphism
with open kernel. Replacing \(t\) by \(tc\) replaces \(u\)
by \(c^{-1}u c\). Conversely \(u\) makes \(C\) itself into
this torsor via left multiplication.

Suppose an automorphism \(a\) of \(F\) preserves the class of
each such torsor. Then it is inner. Indeed for any characteristic
open subgroup \(N\) take the quotient map to \(F/N\).
The closed subset of \(F\) consisting of conjugators inducing
\(a\) modulo \(N\) is nonempty. These sets have the finite
intersection property by replacing finitely many \(N\)'s by
their intersection. They suffice because there are finitely
many open subgroups of any given index, as seen by the images
of a finite generating set in a symmetric group. Intersect
all automorphic images of a given open subgroup to obtain a
characteristic one inside it. Compactness now gives one
conjugator in \(F\). This is the step on
\bookpage{164}{p.~135} after the geometric input in
\cite[XIII, Corollary~2.9]{C5ASGA1} has been used on
the family with disjoint sections \(0,1,\infty\) in odd
residue characteristic. To conclude that the \emph{based}
action is trivial requires the further normalization argument
of \bookpage{163}{\S2.2.7, p.~134}. Indeed an inner action
has multiplier one by abelianization. In the free pro-two
group on \(x,y\), a conjugator fixing \(x\) belongs to
\(\langle x\rangle\) by the centralizer calculation there.
If it is \(x^a\) and sends \(y\) to \(f^{-1}yf\), then
\(fx^a\in\langle y\rangle\). Since \(f\) has both exponent
sums zero, abelianization gives \(a=0\) and \(f=1\).

To see precisely where inertia enters, work over a strictly
henselian trait \(S\) of mixed characteristic with odd residue
characteristic. Write \(f:\mathbb P^1_S\to S\) and
\(g:U\to S\) for its restriction to the complement of the
three sections. In the diagram of XIII, 2.9, read the direct
image of a sheaf on \(U\) there along \(g\), as in 2.1.2
and 2.10. This distinction matters since it is \(f\) that
is proper. The boundary has relative normal crossings.
The constant two-group \(C\) is tame, as is every torsor
under it by 2.3(b). Thus \(R^1g_*C\) is locally constant
constructible by 2.9. Cohomological properness in dimension
at most one identifies its geometric generic stalk with
\(H^1(U_{\bar\eta},C)\), by 1.3.1(ii) or by 1.5(d) applied
to the stack of torsors. Over \(S\) the sheaf is constant.
Hence inertia fixes every class.

\paragraph{What does the action detect?}
For the rational three-punctured line, killing inertia at each
odd prime gives a map from the Galois group \(G\) of the maximal
pro-two extension of \(\mathbb Q\) unramified outside two and
infinity. The target \(J_2\) is the group of normalized pro-two
Grothendieck--Teichm\"uller pairs. Its pro-two property follows
from the action on the free group. The odd multiplier gives the
identity modulo its Frattini subgroup. On every characteristic
finite two-group quotient the kernel of the action on the Frattini
quotient is a two-group. Indeed it acts freely on the lifts of
an ordered basis, since each lift generates, and their number
is a power of two. Pass to the inverse limit.

The group-theoretic input in
\bookpage{138}{Theorem~2.1, p.~109} is a presentation with
specified generators. For complex conjugation \(c=(-1,1)\)
and \emph{any} \(h\) of multiplier \(5\bmod 8\), the map from
the free pro-two product sending the generators to \(c,h\)
is an isomorphism. The proof uses Willwacher's characteristic-two
freeness theorem \cite[Theorem~1.3]{C5AWillwacher2026}.
To see why the marking matters, factor this map as
\[
 C_2*_{\mathrm{pro}\text{-}2}\mathbb Z_2
        \longrightarrow G\longrightarrow J_2,
\]
choosing \(h\) to be the image of a lift of the fifth-power
automorphism on the eighth roots of unity. This cyclotomic field
is unramified away from two. The chosen lift fixes
\(\sqrt{-1}\) and negates \(\sqrt2=\zeta_8+\zeta_8^{-1}\).
Complex conjugation has the opposite two signs. The two
characters form a basis of the quadratic characters of \(G\), since a
squarefree radicand with no odd discriminant divisor belongs to
\(\{1,-1,2,-2\}\). Thus the first map is onto. A proper closed
image would lie in an index-two subgroup, as one sees in a
finite two-group quotient. The composite being an isomorphism,
both arrows are isomorphisms.

This is the argument of
\bookpage{150}{Proposition~2.11, p.~121} and
\bookpage{151}{(2.24), p.~122}, also in
\cite[\S7 and Remark~7.1]{C5AProTwoGT2026}.
The field presentation itself goes back to
\cite[Theorem~1]{LMMarkshaytis}. In the alternative proof
on \bookpage{165}{p.~136} the abstract presentation from
\cite[Theorem~3.7]{C5ANeumann1977} enters only after the actual
map \(G\to J_2\) is known to be onto. A surjective endomorphism
of a finitely generated profinite group permutes, by inverse
image, the finite set of open normal subgroups of each index.
Its kernel therefore lies in all of them.

\paragraph{Does this determine the full profinite group?}
The calculation at two tests characters factoring through
this particular action. In the full group the centralizer of
complex conjugation is generated by complex conjugation
itself \cite[Proposition~4(ii)]{C5ALochakSchneps1997}.
Lochak and Schneps ask in Question~1.2 whether the
multiplier gives the entire abelianization and in
Question~8.1 whether the maximal pro-\(\ell\) quotients
agree for every prime \cite[pp.~3, 5, 16]{C5ALochakSchneps2006}.

Both answers are yes using the unrefereed Lean results of
constantterm \citep[\texttt{Results/Main.lean}, lines
241--243, 263--264]{LMSectionLean}. For the comparison by
GPT-6.3 Astra (OpenAI, Codex, Ultra), see the subsection
on the full arithmetic image in Chapter~1 of the book.
We use the formal result as a cited input. For the Lean
comparison see \citep[log for \texttt{Results},
\texttt{con-leche}]{LMSectionCheck}.

Indeed the theorem uses the invertible profinite pairs
of \citep[\S1, p.~2]{NS2000}. The exponent is \(2m+1\)
and the three braid generators act on four strands.
The proof gives one marking of the geometric fundamental
group of the thrice-punctured line in which every such
outer action is arithmetic. In \texttt{AnabelianGeometry}
see \path{TeichmullerForms/Ihara/IharaIsomorphism.lean},
lines 9--11. Here \texttt{surjectiveForSomeMarking} uses
\texttt{main} from \path{GrothendieckTeichmuller/Assembly/}
\path{GrothendieckTeichmuller/Main.lean}, line~183, and the
passage to the Ihara isomorphism uses
\texttt{lGroupTheorem\_holds}. In \texttt{Action.lean}
in the Ihara directory the marking is chosen in lines 85--89
before the pair in line~90. Changing to the tangential
marking conjugates the entire outer image by one element.
Thus the arithmetic subgroup and the group of pairs have
nested, conjugate images in the outer automorphism group.
These images coincide on every characteristic finite quotient
by equality of their orders, hence everywhere by compactness.
The clause \texttt{LGroupTheorem.drinfeld} recovers the pair
from the outer class. This proves surjectivity for the given
arithmetic injection. Its multiplier is cyclotomic, so
Kronecker--Weber \citep[I, Theorem~4.16]{MilneCFT}
gives the claimed abelianization. Transport of all finite
\(\ell\)-group quotients gives the second answer. This
does not identify the maximal quotient with the group
defined by the pro-\(\ell\) equations in Question~1.5.
The larger group with the pentagon omitted is also separate.

The image equality answers the question at the turn of typescript
pp.~4--5 of the \emph{Esquisse} \citep[online PDF
pp.~5--6]{LMEsquisseEnglish}. In a fixed marking an outer
class is arithmetic precisely when it contains an automorphism
of the indicated pair form satisfying all the equations.
For a proposed automorphism of the whole tower the test on
restriction can only pick out the unique Galois element to
compare with it. Their actions could still differ by an
element in the kernel of restriction. To finish one must
compare on the remaining objects and arrows or show that
this kernel is trivial for the tower in question.

A homeomorphism of the underlying profinite spaces, as in
Combe \citep[Theorem~3.1, p.~11]{LMCombe}, does not determine
the image of a prescribed group homomorphism. For example
\(x\mapsto2x\) on \(\mathbb Z_2\) is a homeomorphism onto
a proper subgroup.

\paragraph{When is a pair invertible?}
Take the two cycle relations and a unit multiplier \(\mu\).
The three-cycle together with duality gives the power rule
up to conjugacy on the third inertia group as well as on
the first two. Duality alone does not give that rule.
Now use \citep[Corollary~B]{LMMonoid} and the covering
argument of Schneps with ChatGPT
\citep[Theorem~I.1 and Proposition~I.2]{LMSchnepsClosed}.
If a proper open subgroup contained the image, its connected
cover of the tripod would have a point of local degree one
over each puncture. Indeed, raising each conjugated power
to \(\mu^{-1}\) gives a conjugate of the original loop.
In the abelianization upstairs the three selected classes
sum to zero by the product relation. But the only relation
on peripheral classes is the sum over \emph{all} punctures.
Thus there is just one point over each puncture and the
cover has degree one. Compactness now gives surjectivity,
and Hopficity gives invertibility. No pentagon is used.
For the separate argument when the multiplier is initially
only odd, see \bookpage{1176}{Chapter~16, p.~1147}
and the pages that follow.

\paragraph{Which solutions lift?}
\phantomsection\label{par:comp-pentagon}
The first calculation takes place in a Lie algebra.
In weight \(n\geq3\), Enriquez and Schneps
\cite[(11) and corollary, p.~4]{LMEnriquezSchneps}
show that every solution modulo two of the linear pentagon
lifts to an integral Lie polynomial solving it. They compare
dimensions using the least number of \(B\)'s in words in
\(A=S^2,B=T,C=[S,T]\) and setting \(A=0\) in the terms with
that number. The rational generation theorem is due to
\cite[Theorem~1.1]{LMOpenAIDD}.

To find a group element, start with the particular generators
of \bookpage{139}{Theorem~2.3, p.~110}. Willwacher's recursion
starts with \(s_3=[S+T,[S,T]]\) and takes the Ihara bracket
with \([S,T]\) on the left at each step. The commutator
\(z_3=[c,h]\) realizes the first symbol modulo two
(\bookpage{145}{Lemma~2.5, p.~116}). For an odd weight \(n\)
and \(t\) the multiplier of \(h\), the element
\[
                hz_nh^{-1}z_n^{-t^n}
\]
has no term in weight \(n\). Its weight \(n+1\) term is even,
and in weight \(n+2\) it gives the required bracket modulo two
(\bookpage{145}{Lemma~2.6, p.~116}). The even term can be
cancelled exactly using even powers of the Hall commutators
already constructed. Every Hall word of that even weight
uses only earlier generators, and doubling a series beginning
in weight \(n+1\) by squaring leaves no term modulo two below
weight \(2(n+1)\). See
\bookpage{146}{Proposition~2.7, p.~117} and
\cite[Proposition~5.1]{C5AProTwoGT2026}.
This gives the elements whose commutators realize the entire
Hall basis. A choice of lifted Lie coefficients alone gives
no such recursive construction in the group.
For the comparison of the filtration with the projection see
\bookpage{147}{p.~118}.

\paragraph{A word in the profinite group.}
\label{par:comp-closed}
For the comparison with Furusho's Question~14
\citep[p.~555]{LMFurusho2010}, the input is now a word \(w\)
in the free profinite group satisfying the four-strand pentagon.
There is no choice of lift of Lie coefficients here.
Read \bookpage{1669}{Chapter~21, p.~1640}
with \citet[Theorem~A]{LMWuPengPentagon} and Leila Schneps
with ChatGPT \citep[Part~III]{LMSchnepsClosed}.
In the free profinite product of two involutions \(X,Y\)
write \(x=XY\). The linking numbers of the first and last
adjacent pairs in the pentagon force the two exponent sums
of \(w\) to vanish. Thus \(w(X,Y)=x^m\) with \(m\) even.

Why can one prime not choose its sign independently?
At \(X,Y\) the hexagon with half-exponent \(s\) reduces to
\[
                  Y^s x^m X^s=x^s .
\]
Indeed \(w(X,x^{-1})\) is a rotation. Replacing \(X\) by \(Y\)
while fixing \(x\) fixes this rotation, and the two outside
factors on the right cancel by symmetry. Even \(s\) therefore
forces \(s=m\) and odd \(s\) forces \(s=-1-m\), in the whole
of \(\widehat{\mathbb Z}\). For \(w=1\) a square root of one
negative only at two misses both choices.

For existence, Schneps with ChatGPT keep a second coordinate
on every strand. Under a positive crossing the label \(a\)
passing over \(b\) changes \(b\) to \(aba^{-1}\) and multiplies
its second coordinate on the left by \(a\). A strand labelled
\(1\) still records this multiplier. Inserting that strand in
each of four places in the pentagon gives four equations.
On the other three strands write \(a',b',c'\) for the labels
after the braid \(w(x_{12},x_{23})\). The equations transport
the hexagon from
\((a,b),(ab,c),(b',c')\) to \((a',b'c')\).
For \(a=XY,\ b=Y,\ c=Z\) with a third free involution \(Z\),
the first three tests are dihedral. The last pair generates
the free subgroup on \(XY,XZ\) by Lemma~III.4. Applying the
inverse braid to \(X,Y,Y\) shows that the rotation \(x\)
has a \((1+2m)\)-th root in the rotation group. Thus \(1+2m\)
is a unit. Exchanging the generators gives its negative.

Wu and Peng transport the same four frames to compare
multiplicities of labelled triangles. For the precise comparison
by GPT-6.3 Astra (OpenAI, Codex, Ultra), see
\bookpage{1672}{p.~1643}. Precomposition on
their fibre uses the inverse braid. On the three frames one
must allow powers of the respective labels with exponents
\(i,i+j,j\), where \(i,j\) are the two exponent sums. They
vanish here. The four edges then give the identities numbered
\(2,3,4,1\) in \citep[p.~16]{LMSchnepsClosed}.
For an involution in the full group the unique word of
\bookpage{1663}{Chapter~21, p.~1634}
satisfies the pentagon. These two global signs therefore
give exactly two conjugators from complex conjugation.
This assertion concerns a single marked group.
It does not settle uniqueness of a lift through filling.

\section{Which maps of groupoids come from an object?}
\label{sec:comp-induction}

In \S4 (scans~16--18) Grothendieck asks how to recover
\(S\) given the projection \(\mathcal E/S\to\mathcal E\).
The words specifying the base are essential.
For discrete groupoids see
\bookpage{1135}{Proposition~16.8, p.~1106}. For profinite
groups see \bookpage{1136}{Proposition~16.9, p.~1107}.
For a morphism
\(a:\mathcal F\to\mathcal E\), lifts to the slice over \(T\),
with specified comparison back to \(a\), are classified by
sections \(t:1\to a^*T\)
\cite[IV, Proposition~5.12 and Exercise~5.14]{LMSGAIV}.
Take the inverse image of the diagonal section of \(T\times T\)
over \(T\). Conversely send \(Y\to T\) to \(1\times_{a^*T}a^*Y\)
using \(t\). This is a geometric inverse image, by left
exactness and preservation of colimits between Grothendieck
topoi. Pullback of the projection of \(Y\) along the diagonal
recovers the original object in the slice. Hence for equal
sections there is a unique compatible comparison, and for
unequal sections none. With \(a\) the projection for \(S\)
this gives precisely the maps \(S\to T\), compatibly with
composition. A specified equivalence over the base thus gives
one isomorphism \(S\simeq T\). There may be several if the
equivalence is unspecified.

For a functor \(p:D\to C\) of small groupoids the answer on
scan~17 is that the induced morphism \(\widehat D\to\widehat C\)
is a slice projection up to equivalence over \(\widehat C\)
exactly when \(p\) is faithful. Here is the factorization used
in \cite[A.13]{LMTopoi}, a case of that of Street and Walters
\cite{LMStreetWalters}. We use the construction and variance of
Mimram and Di Giusto \cite[Appendix~D, pp.~22--23]{LMMimramDiGiusto}.
Take the presheaf
\[
 S_p(c)=\pi_0(c\downarrow p),\qquad
               (d,\gamma:c\longrightarrow p(d))
                         \longmapsto[d,\gamma].
\]
Restriction is precomposition of \(\gamma\). For any
presheaf \(S\), passing to the fibres over its elements
identifies the slice with presheaves on the category of
elements \(\int_C S\). The inverse takes the disjoint sum of
these fibres at each \(c\). The projection to \(C\) is
faithful since the arrow between labelled objects is determined
by its image. This proves necessity by \S\ref{subsec:comp-hom}.

Conversely \(d\mapsto(p(d),[d,1])\) gives a functor
\(D\to\int_C S_p\) over \(C\). An arrow between two images over
\(u:p(d)\to p(d')\) exists precisely if
\([d,1]=[d',u]\). Composing a zigzag in the comma groupoid
gives exactly a lift of \(u\) between \(d\) and \(d'\).
Faithfulness makes it unique. Also \(\gamma\) exhibits
\((c,[d,\gamma])\) as isomorphic to the image of \(d\).
This gives the equivalence.

The margin of scan~18 asks for the isomorphisms between
pairs \cite[S11--S12]{LMEnvelopeNotes}. For two faithful
functors \(p_i:D_i\to C\) the pair
\((f:D_1\to D_2,\alpha:p_2 f\simeq p_1)\) induces
\[
              [d,\gamma]\longmapsto
                     [f(d),\alpha_d^{-1}\gamma].
\]
Naturality ensures well-definition. Two pairs \((f,\alpha)\)
and \((g,\beta)\) give the same map precisely when there is
an \(\eta:f\Rightarrow g\) with
\(\alpha=\beta\circ(p_2\eta)\). Indeed equality at \([d,1]\)
gives an arrow over \(\beta_d^{-1}\alpha_d\). Faithfulness
makes it unique and proves naturality by projection. Conversely
this arrow compares the two representatives on every class.
All maps arise, by taking the functor on categories of elements
and transporting along the two equivalences.

\subsection{Which subgroups give slices for a field?}
\label{subsec:comp-orbit}

On scan~18 the insertion about profinite groupoids changes
the condition on a subgroup \cite[S13--S14]{LMEnvelopeNotes} and
\cite[A.14]{LMTopoi}. For \(G\) profinite write \(B(G)\) for
continuous actions on discrete sets. For \(G=\operatorname{Gal}(k_s/k)\)
these are precisely the étale schemes over \(k\)
\cite[Lemma~58.2.2 and Remark~58.2.3]{LMEtalePoint}.
Indeed each is a disjoint union of spectra of finite separable
extensions. The orbit of an embedding has stabilizer the
open subgroup fixing its image. Conversely \(G/J\) gives
the fixed field \(k_s^J\), and a coset \(gJ\) fixed by \(H\)
gives exactly an embedding \(k_s^J\to k_s^H\).
The action groupoid on a finite union of orbits is an inverse
limit of finite action groupoids. Use the open normal subgroups
contained in the kernel of the action. An infinite disjoint
union has noncompact discrete object space, so use this
description orbit by orbit.

For a continuous homomorphism \(u:H\to G\) of profinite groups,
the induced morphism \(B(H)\to B(G)\) is a slice projection
up to equivalence over \(B(G)\) if and only if \(u\) is
injective with open image. Indeed the earlier orbit calculation
\[
                   B(G)/(G/J)\simeq B(J)
\]
holds for open \(J\). The stabilizer of \([g,y]\) in
\(G\times_J Y\) is \(gJ_y g^{-1}\), which is open in \(G\).
The inverse image becomes restriction to \(J\).
Compactness and Hausdorffness identify \(H\) topologically
with its image if \(u\) is injective. This proves sufficiency.

For necessity, connectedness of \(B(H)\) forces the object
defining the slice to be a single nonempty orbit \(G/J\).
We check that the resulting equivalence \(B(H)\simeq B(J)\)
recovers the topological groups. For any profinite \(P\),
a point of \(B(P)\) with inverse image \(F\) gives right
torsors \(F(P/N)\) under \(P/N\) by the earlier calculation
on the regular action. Choose compatible elements \(t_N\) in
these finite sets by compactness, since a common refinement
solves finitely many conditions. For \(x\in X\) fixed by \(N\)
send \(x\) to \(F(e_x)(t_N)\), where \(e_x:P/N\to X\)
takes \(1\) to \(x\). This is independent of \(N\), by common
refinement. It identifies \(F\) with the forgetful functor on
every regular quotient by the torsor property, hence on all
actions by taking orbit quotients and sums. A natural
endomorphism commutes with the right translations of \(P/N\).
It acts there by left multiplication, coherently in \(N\),
thus by an element of \(P\). The maps \(e_x\) determine all
its other values. The topology of pointwise convergence
recovers the topology on \(P\) since stabilizers of identity
cosets recover all open normal subgroups.

Thus the equivalence gives an isomorphism \(H\simeq J\).
The comparison over the base identifies \(u\) with its composite
with \(J\hookrightarrow G\), up to conjugacy from choosing the
fibre identification. This proves necessity. For instance
\(1\to\widehat{\mathbb Z}\) fails the open image test.

This calculation explains the choice between a group and its
opposite at 149/3. Postcomposition on embeddings gives the
left Galois action on the fibre. The point has the opposite
automorphism group by passage to mates. The same fibre is
the stalk of the corresponding étale sheaf
\cite[Theorem~59.56.3]{LMGalStalk}.

\subsection{A sheet of the cyclic covering}

The open subgroup describes a chosen sheet. It matters which
group acts when that sheet is changed
(\bookpage{1071}{\S15.1.2, p.~1042}). Consider the example
in Tome~III.A, \bookpage{600}{Proposition~8.5, p.~571},
\bookpage{600}{proof beginning on p.~571}, especially
\bookpage{603}{step~6, p.~574} and
\bookpage{604}{its two lifts on p.~575}. For the deck
comparison see also \cite[Proposition~32.5, pp.~123--124]{C5AArithmeticQuotient2026}.
Take \(p\ge5\) prime and write \(C_p\) for the smooth projective
curve with function field given by
\[
                      w^p=t(t-1).
\]
Above \(X=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\)
this gives a finite étale cover \(Y_p\), geometrically
connected by the valuation one at zero. Positive loops around
zero and one each multiply \(w\) by \(\zeta_p=\exp(2\pi i/p)\).
By the comparison with topological coverings
\cite[XII, Theorem~5.1 and Corollary~5.2]{C5ASGA1}, its
geometric subgroup \(K\) is therefore the kernel of the map
from the geometric fundamental group \(F\) sending both
generators to \(1\) in \(\mathbb Z/p\). Here \(F\) is the
full profinite group. The passage to the projective curve
uses \emph{finite} étale covers of \(Y_p\). Normalization
extends them across the punctures, and trivial inertia at
the punctures characterizes étaleness of the extension
\cite[Lemma~58.13.2]{LMStacksRamification}.

Choose a sheet above a rational tangential base point. The
corresponding arithmetic subgroup \(\Pi_Y\) intersects \(F\)
in \(K\) and maps onto \(G_{\mathbb Q}\) by geometric
connectedness \cite[IX, Theorem~6.1]{C5ASGA1}. For \(\sigma\)
in this Galois group choose a lift \(\tau\in\Pi_Y\) and
compare it with the lift \(s(\sigma)\) given by the tangent
on \(X\). Then
\[
      \tau=f s(\sigma),\qquad f\in F .
\]
On the abelianized geometric group after filling the punctures,
changing \(\tau\) within \(\Pi_Y\) has no effect, since the
change is inner by \(K\). The discrepancy coming from \(f\)
can still be the deck action of its class in \(F/K\).
Indeed the permutation by \(f\) determines its coset,
and two choices inducing the same change differ by \(K\).
On compact homology the deck operator is generally visible.
For example choose the rational point at infinity to map
\(C_p\) into its Jacobian. By
\cite[Proposition~9.1, pp.~30--31]{LMJacobian}, this gives
an isomorphism on abelianized geometric fundamental groups.
Already on differentials the nontrivial deck operator has
eigenvalue \(\zeta_p\) on \(dw/(2t-1)\). This form is
regular since \(2t-1\) is a parameter at the finite branch
points of the map to the \(w\)-line, and its order at infinity
is \(p-3\). A trivial action on integral homology would fix
all periods, forcing the difference of the two forms to be
exact and hence zero on this compact surface.

Over \(\mathbb Q(\zeta_p)\) the deck transformations are
defined over the ground field. Thus the arithmetic action
commutes with them and the discrepancy on this subgroup is
a character with values in the image of the deck group.
Explicitly, multiplication of two lifts multiplies the two
discrepancies since conjugation fixes the deck operators.
The character is continuous since the actions are continuous
and the image is finite. Its restriction to any pro-two
subgroup is trivial because the deck group has odd order. This
already proves agreement on the pro-two element
used on \bookpage{604}{p.~575}. We can say more for the tangent \(\overrightarrow{01}\).
As in \cite[author p.~7, (2.1)]{NS2000}, the section acts
on coefficients, fixing the fractional powers of \(t\).
The \(p\) sheets are
\[
           w_j=-\zeta_p^j t^{1/p}(1-t)^{1/p},
                    \qquad j\in\mathbb Z/p\mathbb Z ,
\]
where the root of \(1-t\) is the rational power series
with constant term one. Consequently \(s(\sigma)\)
sends \(j\) to \(\chi(\sigma)j\) for the cyclotomic
character \(\chi\). The sheet with \(j=0\) is fixed over
\(\mathbb Q\). Over \(\mathbb Q(\zeta_p)\) all the sheets
are fixed, so one may take \(\tau=s(\sigma)\) for any
choice of sheet. This proves agreement before taking
the pro-two subgroup.

The choice of tangent matters. If \(t=2u\) and the section
fixes \(u^{1/p}\), the leading coefficient contains
\(2^{1/p}\). Over \(\mathbb Q(\zeta_p)\) the permutation
now translates the indices by the exponent of
\(\sigma(2^{1/p})/2^{1/p}\) in \(\mu_p\). Some translation
is nonzero, since \(2\) is unramified in this cyclotomic
field and has valuation one there.

%% file: curves.tex
\section{Do all open hyperbolic curves have the same universal cover?}
\label{sec:comp-open}

At 5.1 (scan~19) the field \(K\) is finitely generated over
\(\mathbb Q\). Grothendieck takes a smooth projective scheme
\(X\) of dimension at most one with a finite reduced marking
\(S\) on its curve components. A morphism to \((X,S)\)
has to carry \emph{precisely} the marked points into \(S\).
The marking upstairs is the reduced inverse image. Already
this requirement explains why Belyi's theorem does not
settle the question in the margin of scan~20.

\subsection{The numerical test}

For each geometric curve component write \(g\) for the genus,
\(n\) for the number of marked points, and \(U\) for the
complement. The test in 5.2(d) is \(2g-2+n>0\).
For its equivalents in characteristic zero see
\bookpage{1466}{Proposition~18.1, p.~1437}. The adjective
in 5.3 is read in two ways \cite[scan~20]{LMScanTwenty}.
In both cases we use \emph{anabelian}, the term for the
hyperbolic curves of this discussion. The test is invariant
under extension of algebraically closed fields. It is a test
on curves, leaving the isolated points in 5.1 to be considered
separately.

Why is the test equivalent to noncommutativity in (a)?
In characteristic zero the geometric étale group has generators
\(a_j,b_j\) for the handles and \(c_i\) for the punctures,
subject in the profinite sense to the one relation
\(\prod [a_j,b_j]\prod c_i=1\)
\cite[XIII, Corollary~2.12 and proof]{C5ASGA1}.
With punctures one eliminates the last \(c_i\). A free group
of rank at least two surjects onto \(\mathfrak S_3\). So does
the proper group for \(g\geq2\), using two \(a_j\) alone.
In the remaining cases the group is abelian.

The finiteness of automorphisms in (b) follows on taking
\(Z=U\) in (c), the finiteness of nonconstant maps from
each connected reduced scheme \(Z\) of finite type.
For (d) implying (c), take a dense smooth affine open of
each positive-dimensional irreducible component. A nonconstant
map restricts on the components where it varies to a
separably dominant map missing the reduced boundary of
a smooth proper pair of log canonical degree \(2g-2+n>0\).
Thus the finiteness theorem of Bartsch and Javanpeykar applies
\cite[Theorem~1.1]{LMBartschJav}. On each such component
the restriction determines the map by separatedness.
The constants on the remaining components are forced by
the intersections and connectedness. There are finitely many
components and reducedness makes these restrictions determine
the original map. When (d) fails, the sphere, affine line,
multiplicative group and elliptic curve all have infinitely
many automorphisms.

The characteristic-zero hypothesis here comes from 5.1.
In positive characteristic \(p\), the maps \(t\mapsto t^{p^j}\)
on the three-punctured line already separate (c) and (d)
\cite[S17]{LMEnvelopeNotes}. They are taken with identity
on the constants.

\subsection{The question in the margin}

After choosing an embedding in \(\mathbb C\), all the
hyperbolic curves have the upper half-plane as analytic
universal cover, as suggested in (e). Indeed uniformization
leaves only the sphere and the plane as alternatives
\cite[VI, p.~38]{LMKovalev}. A free action on the sphere
is trivial. A free properly discontinuous action on the plane
is by translations of rank at most two, giving just the three
other exceptions above.

In (f) take the ground field to be
\(k=\overline{\mathbb Q}\). The marking condition is partly
obscured \cite[S18--S19]{LMEnvelopeNotes}. Suppose first that
the curve is affine. Interpret its universal algebraic cover
as the inverse limit over all pointed connected finite étale
covers, and forget the projection. File~149, scan~62, gives
the criterion for two such limits to be isomorphic over \(k\).
The curves must have a common finite étale cover.
See Vakil and Wickelgren \cite[\S3.7.1]{LMVakilWick} on
the projective question and the general curve argument in
Tome~III.B \cite{LMIIIBpublic},
\otherpage{1244}{Proposition~26.40, p.~1213} and
\otherpage{1245}{the converse on p.~1214}.

In the affine case the proof is short
(\bookpage{1469}{Proposition~18.2, p.~1440}). Use an isomorphism
of limits to map one limit to the other base curve \(V\).
This map comes from a finite level \(U_i\) because \(k[V]\)
is finitely presented. Use the inverse isomorphism and the
same argument with \(U_i\) as target. After refinement we
have \(V_j\to U_i\to V\) with composite the covering
projection. Both maps are nonconstant, hence dominant
between integral curves. Thus the inclusions
\(k[V]\subset k[U_i]\subset k[V_j]\) make the intermediate
ring a finite module over \(k[V]\), by noetherianity.
Both maps are finite and onto. Ramification indices multiply
to one, so both maps are étale by smoothness of the curves
and characteristic zero. Conversely, pointed covers of a
common cover are cofinal on either side by taking the
pointed component of each fibre product.
If the intended curve is proper, no finite cover of it can
be a finite cover of the affine three-punctured line, since
a proper affine curve would have dimension zero.

For \(T=\mathbb P^1_k\setminus\{0,1,\infty\}\), how often can
the affine comparison hold? By Mochizuki's isogeny theorem
\cite[Theorem~4.2]{LMMochCorr}, only finitely many isomorphism
classes of a given hyperbolic type can share this universal
cover. Already the four-punctured lines \(U_a=T\setminus\{a\}\)
run through infinitely many classes by the cross-ratio.
Here is a test distinguishing two of them explicitly
(\bookpage{1470}{Proposition~18.3, p.~1441}).

\begin{proposition}
The universal algebraic covers of \(U_{-1}\) and \(U_{2^{-40}}\)
are different, although both geometric profinite groups are
free of rank three.
\end{proposition}
\begin{proof}
The first curve covers \(T\) via \(z\mapsto z^2\).
Consequently it suffices to exclude a common cover of the
second curve and \(T\). If one existed, pass to \(\mathbb C\)
and use the upper half-plane covering the common cover.
The two base groups of deck transformations then have a
common finite-index subgroup. The group for \(T\) is the
image of the principal subgroup of level two in the modular
group \cite[pp.~415--416]{LMFilom}. Use the calculation in
Tome~III.B, \otherpage{1441}{Lemma~29.10, p.~1410} and
\otherpage{1442}{p.~1411}, as follows.

Every element of the second group commensurates
\(\mathrm{PSL}_2(\mathbb Z)\), hence preserves the set
\(\mathbb P^1(\mathbb Q)\) of parabolic fixed points.
Indeed a parabolic integer matrix has a rational eigenline
and every rational point is a translate of infinity.
Passing to finite index preserves the set by taking powers.
The images of \(0,1,\infty\) therefore give a rational
matrix representative \(A\). Thus
\(\operatorname{tr}(A)^2/\det A\) is rational. It is also
an algebraic integer, since some power of a determinant-one
lift lies in \(\mathrm{SL}_2(\mathbb Z)\), so both eigenvalues
are algebraic integers. For a hyperbolic element this squared
trace is at least five. Conjugating to \(z\mapsto e^l z\),
\(l>0\), gives squared trace \(4\cosh^2(l/2)\) and minimum
displacement \(l\) by integrating \(d\log\Im z\). Thus a
loop in this class has length at least
\(2\operatorname{arcosh}(\sqrt5/2)>3/4\) in curvature \(-1\).

Put \(a=2^{-40}\). The circle \(|z|=\sqrt a\) in \(U_a\)
separates two points from two, so in homology it is neither
zero nor a multiple of a single peripheral. Every representative
meets the compact complement of four disjoint cusp neighbourhoods.
The class is hyperbolic. A parabolic class would admit arbitrarily
short representatives high in a half-plane coordinate, whereas
on a compact set the injectivity radius is bounded below.
But by inclusion of \(a<|z|<1\) and Schwarz--Pick, the length
of the circle is at most
\[
  \frac{2\pi^2}{\log(1/a)}=\frac{\pi^2}{20\log 2}<\frac34,
\]
by the metric on the central circle of an annulus
\cite[Theorem~10.5 and Example~12.1]{LMBeardonMinda}.
This is a contradiction.
\end{proof}

The resolution is visible on scan~484. In the proof of
Belyi's theorem \cite[Theorem~4]{LMBelyi}, start with any
nonconstant function on the projective curve and add the
images of all the markings to the branch values before
reducing this finite set to \(0,1,\infty\). For the resulting
map \(b\) one has \(S\subseteq b^{-1}\{0,1,\infty\}\).
Thus \(b^{-1}T\) covers \(T\) and is contained in \(U\).
For \(U_{2^{-40}}\) it must be a proper open. Filling the
extra punctures kills the closed normal subgroup generated
by their inertia groups. A cover extends étale over those
punctures precisely when their inertia acts trivially
\cite[Lemma~58.13.2]{LMStacksRamification}.
This is how the construction of
\cite[D.14]{LMTeichPush} obtains the required arithmetic
group. The set of extra punctures is Galois-stable when
the map and marking are defined over the ground field.
The open subgroup alone describes the curve before filling.

%% file: maps.tex
\section{Do point sections suffice to recover maps of curves?}
\label{sec:comp-hom}

At 5.4 (scans~21--22) Grothendieck attaches to a scheme \(X\)
over \(K\) its groupoid of fibres on finite étale covers,
together with the projection to the groupoid of \(K\).
Conjecture~5.5 asks for full faithfulness on certain smooth
projective schemes of dimension at most one. For a curve
component the genus is at least two. The isolated points
are separate objects. The parenthesis on scan~23 would put
these points among the marks, which in 5.1 were required
to lie on curves \cite[S1]{LMDiscNotes}. We take the
proper curves here without marks. As on scan~19, the field
\(K\) is finitely generated over \(\mathbb Q\).

\paragraph{Which extensions come from curves?}
Recovering maps presupposes that we have curves. For the
earlier question of recognizing their arithmetic groups see
the \emph{Esquisse}, \S3, file~119, PDF~19--20 and~95--96
\citep[online PDF pp.~13--15]{LMEsquisseEnglish}.
Over a number field, Chapter~18 of the book gives both the
construction by covers and filling, and a comparison with
\citep[\texttt{Challenge.lean}, lines 35551--35557,
35582--35596]{LMSectionLean}. In the one-place criterion
one starts with the projection onto \(G_K\) and a hyperbolic
surface presentation of its kernel. A curve realization at a
finite extension of one completion must be accompanied by
the Hodge--Tate test at all levels for almost all primes.
Use all continuous additive \(\mathbb Q_p\)-characters of the
geometric kernels, without imposing vanishing at cusps.
For every embedding of the level's algebraic closure in
\(\mathbb C_p\) the weight-zero and weight-one parts of the
action on the columns of character values must span. The proof
then realizes globally the very family of cusp groups in
the local model. Erasing a cusp condition on characters
and filling a puncture on the curve are different operations.

\subsection{The comparison over the base}

Write \(G=G_K\). After choosing fibres on connected schemes
the structure maps read \(p_X:E_X\to G\) and \(p_Y:E_Y\to G\),
where \(E_X=\pi_1(X)\). An arrow over the base is represented by
\[
  h:E_X\longrightarrow E_Y,\qquad b\in G,\qquad
                  p_Y h=\operatorname{Int}(b)p_X .
\]
An isomorphism of representatives is an \(m\in E_Y\) taking
\((h,b)\) to \((\operatorname{Int}(m)h,p_Y(m)b)\).
These are the two naturality conditions. In 5.5 bis a
path from the image of the source fibre to the chosen
target fibre produces the actual representative
\cite[A.1]{LMPointsSections}. Only path changes above the
same base path are geometric conjugations.

For \(Y=\operatorname{Spec}L\), \(L/K\) finite in \(\overline K\),
the map \(p_Y\) is inclusion of \(G_L\). Hence \(h\) is forced.
The choices of \(b\) up to isomorphism are
\[
  G_L\backslash\{b\in G:b p_X(E_X)b^{-1}\subset G_L\}.
\]
The corresponding field embedding is \(b^{-1}|_L\).
Its image is fixed by \(p_X(E_X)\). Conversely a fixed
embedding gives a section of the finite étale cover
\(X\times_K\operatorname{Spec}L\) of \(X\), hence a
\(K\)-map to \(Y\) \cite[Expos\'e~V, 5.7]{C5ASGA1}.
For a proper connected curve \(X\) this fixed field
is its field of constants \(H^0(X,\mathcal O_X)\).
Indeed after base change to \(\overline K\) the algebra of
global functions is a product of copies of \(\overline K\)
indexed by embeddings of the constants. Its primitive
idempotents give the geometric components, and the
homotopy sequence over the constants identifies the
image with the selected stabilizer \cite[R7]{LMDiscNotes}.

For connected \(X,Y\) as in 5.5 without marks, first apply
this calculation to the field of constants of \(Y\).
It gives an embedding into the field of constants of
\(X\). Extend the scalars of \(Y\) along this embedding.
Over the resulting common field both schemes are geometrically
connected. We can thus work with \(p_X,p_Y\) surjective,
making \(b=1\) by choosing \(m\) above \(b^{-1}\).
The remaining changes are by \(\Delta_Y=\ker p_Y\).
When the source is a point, the classes are precisely
sections modulo \(\Delta_Y\), as on scans~62--64.
A curve source also admits maps to a point. Composing with
a section gives an entire class of homomorphisms which
must be considered alongside the open ones.

\subsection{Using only finite extensions}

We give the implication from sections to maps in
\bookpage{1508}{Theorem~18.18, p.~1479}.

Fix a smooth proper geometrically connected curve \(Y/K\)
of genus at least two. Suppose that over each finite
extension of \(K\) every section class of \(Y\) comes
from a rational point. Then for every smooth proper
geometrically connected curve \(X/K\) of genus at least
two we have a bijection
\begin{equation}\label{eq:comp-proper}
 \operatorname{Hom}_K(X,Y)\longrightarrow
             \operatorname{Hom}_{G}(E_X,E_Y)/\Delta_Y .
\end{equation}
The same holds after finite extension. With point sources
included, the converse is immediate.

The generic point suggests another route on scan~68
\cite[R18--R19]{LMSectionsFirst}. If one also knows
the assertion over \(K(X)\), the resulting rational map
extends by properness, and \(G_{K(X)}\to E_X\) is onto
since connected finite étale covers of \(X\) are integral.
Compare the more general argument for normal sources
in \cite[Theorem~9.1 and Corollary~9.3]{LMBrescianiGerbe}.
To keep just finite extensions we use instead
\cite[F.29]{LMPointsSections} and the Jacobian argument of
Carlson and Stix \cite[Propositions~3.14, 3.16 and~3.17]{LMPointHom}.

\begin{proof}[Proof of \eqref{eq:comp-proper}]
Mochizuki identifies the open-image classes in
\eqref{eq:comp-proper} with dominant morphisms \cite[Theorem~16.5 and the remark on
full profinite groups, p.~86]{LMOpenHom}. Both curves are
smooth and \(Y\) is hyperbolic. The field is sub-\(p\)-adic.
Embed a transcendence basis as algebraically independent
elements of \(\mathbb Q_p\) and embed \(K\) in a finite extension.

Let \(h\) have nonopen image. Over every finite extension
it takes point sections to point sections by hypothesis.
They determine their points. Indeed for any abelian
variety \(A\) over such a field \(k\) one has
\(\bigcap_n nA(k)=0\). Spread a nonzero point as a
nowhere-zero section of an abelian scheme on a normal
integral base of finite type over \(\mathbb Z\), shrinking
as needed. At a closed point take \(n\) to be the order
of the finite group of points of the fibre over the
residue field. A rational \(n\)-division point would
extend over this base by normality, since multiplication
by \(n\) is finite \cite[Proposition~20.7]{LMAbelian}.
Reduction gives a contradiction. Apply this to \(J_Y\)
and use multiplication covers to distinguish any two
points by their difference in the Jacobian. See Tome~III.B
\cite{LMIIIBpublic}, \otherpage{45}{Proposition~1.17, p.~14}.

Thus \(h\) induces a Galois-equivariant function
\(u:X(\overline K)\to Y(\overline K)\). The assignment
\([x-x_0]\mapsto [u(x)-u(x_0)]\) respects relations.
Work over a finite extension containing the points in a
relation. Identify geometric abelianizations using the Jacobians
\cite[Proposition~9.1]{LMJacobian}. Pull multiplication by \(n\)
back along Abel--Jacobi based at \(x_0\). Using sheets \(0,v\)
over \(x_0,x\), with \(nv=[x-x_0]\), the section difference
modulo \(n\) gives the Kummer cocycle \(\sigma v-v\), up to a
coboundary. Its class maps to the corresponding class for
the images. Thus their relation vanishes modulo every \(n\),
and we apply the intersection calculation.

Take a connected finite étale cover of \(Y\) whose group
contains the image of \(h\). It is geometrically connected
since the image maps onto \(G\). Its genus can be taken
greater than \(g_X\), by Riemann--Hurwitz and the infinite
index of the closed image. The lifted map still takes point
sections to point sections after finite extension. Indeed
a lifted section fixes a sheet above the corresponding
point, precisely the condition for that lift of the point
to be rational. Apply the Jacobian argument to this cover.
By Riemann--Roch every class of degree zero on \(X\) is a
sum of \(g_X\) classes \([x-x_0]\). Hence the closure of
the image subgroup lies in a sum of \(g_X\) translates
of the Abel--Jacobi curve upstairs. Its dimension is at
most \(g_X\), so it is a proper subgroup and meets that
generating curve in finitely many points. Their differences
generate a divisible group, being the image of the
Jacobian on algebraically closed points. It is finitely
generated, hence zero. Thus the lifted point map and \(u\)
are constant.

Now choose a finite extension \(k/K\) and lifts with
\(hs_x=s_y\) over \(G_k\), \(y=u(x)\). For each open
characteristic \(N\subset\Delta_Y\), take the covers
over \(k\) with groups \(H=Ns_y(G_k)\) and \(J=h^{-1}(H)\).
Both project onto \(G_k\). The restriction \(J\to H\)
still has nonopen image and preserves point sections after
extension. The same proof gives constancy on this pair of
covers. But the map on the sheets over \(x\) is
\[
       aJ\longmapsto h(a)H,\qquad a\in\ker p_X .
\]
Indeed \(a^{-1}s_x a\) maps to \(h(a)^{-1}s_y h(a)\)
over a field splitting the fibres. Comparing with the
identity sheet gives \(h(\ker p_X)\subset N\) for every
\(N\), hence triviality since \(\Delta_Y\) is topologically
finitely generated. So \(h\) factors through a section over
\(K\). The hypothesis gives a point, unique by Kummer
injectivity. Its constant map realizes \(h\). The two
cases are disjoint since a section has infinite index.
\end{proof}

\paragraph{How far the reduction goes.}
For a number field \(K\) the proper section theorem of
\texttt{constantterm} supplies the hypothesis over every
finite extension, since each is again a number field
\cite[\texttt{Results/Main.lean}, lines 234--236 and 259]{LMSectionLean}.
In \texttt{Challenge.lean}, lines 29445--29501, a path
above \(1\) preserves the embeddings on constant covers.
The point map transports the Galois action on the fibre
at the point by such a path. Thus the bijection is for
the very section classes used here. Sutherland reports a
successful \texttt{con-leche} comparison with the formal
statements \cite{LMSectionCheck}. The interpretation of
the point map is a further step due to GPT-6.3 Astra in Codex, also taken in the analysis for Tome~III.B.
Consequently \eqref{eq:comp-proper} holds over number
fields without a separate local hypothesis.

For a field finitely generated over \(\mathbb Q\), the
number-field result and \cite[Theorem~C]{LMSaidiSC}
cover proper targets that descend geometrically to
\(\overline{\mathbb Q}\). For a non-isotrivial \(Y\)
the same deduction uses the separate preprint assertion
\cite[Theorem~A]{LMGoelSection}. Both conditions on
the geometric curve persist under finite extension.

There is also a local use of the proof
(\bookpage{1512}{Proposition~18.20, p.~1483}). If one assumes
the proper local section assertion over a finite extension
of \(\mathbb Q_p\) containing \(K\) and over its finite
extensions, every nonopen \(h\) kills \(\ker p_X\).
Indeed base change pulls back the two arithmetic
extensions without changing the geometric groups
\cite[Expos\'e~X, Corollaire~1.8]{C5ASGA1}. The index remains
\([\Delta_Y:h(\ker p_X)]\). For the local Kummer argument,
a compact open subgroup of the local points of a Jacobian
is isomorphic to \(\mathbb Z_p^d\) by the local logarithm.
Multiplying by its index first and then by arbitrarily
large powers of \(p\) gives the same zero intersection.
The proof on the sheets applies. The section obtained
over \(K\) still has to be identified over \(K\).
See \cite[Theorem~1.1 and \S7]{LMLocalSection},
\cite[Theorem~C, odd primes]{LMGoelSection} and the explicit
hypothesis in Tome~III.B,
\otherpage{1264}{Definition~27.21, p.~1233}.

Finally, the margin on scan~23 refers to \S9.
Its tangents are at deleted points
\cite[A]{LMSectionsFirst}, \cite[\S\S15.20--15.26]{LMDeligneTangent}.
For example, on
\(\mathbb P^1-\{0,1,\infty\}\) the tangent \(1\) at zero
gives a section by fixing compatible formal roots of \(z\)
in the Puiseux field and acting on the coefficients.
On the covers extracting \(n\)-th roots of \(z\) and
\(1-z\) its two Kummer classes vanish, using the series
for \((1-z)^{1/n}\) with constant term one. Over
\(\mathbb Q\) a point with this property would have
\(z=1\), since a rational number that is an \(n\)-th
power for every \(n\) is one. That point is deleted.
This explains the warning on scan~64 and the need to
treat the boundary separately. Over a number field the
open theorem \cite[\texttt{Challenge.lean}, lines
35054--35083]{LMSectionLean} puts every section of
a hyperbolic open curve either at an interior rational
point or in a decomposition group above a rational cusp.
The supporting point is unique. At a cusp this allows
many section classes. Over \(\mathbb Q\), replacing the tangent
\(1\) at zero by \(2\) changes the Kummer class of \(z\)
already on the double cover. Indeed in the new parameter
\(t=z/2\) a square root of \(z\) is \(\sqrt2\,t^{1/2}\).
Thus the two sections have the same supporting cusp.
One fixes both sheets and the other permutes them
through the quadratic character of \(2\).

%% file: quilt.tex
\section{A comparison from \S26. Changing the lift}
\label{sec:comp-quilt}

On scan~329 of file~140-2 Grothendieck compares the
extensions of (24) and (25). There are two choices. One
identifies the algebraic closure with the algebraic
numbers in \(\mathbb C\). The other identifies the
geometric coverings. The latter introduces an inner
ambiguity. Conjugating the first choice reverses the
orientation on scan~330. In (26), scan~331, the geometric
image \(\Sigma\) survives and the arithmetic group acts
through its normalizer. Scan~332 asks whether the induced
map from the absolute Galois group of \(\mathbb Q\) to
\(N(\Sigma)/\Sigma\) is an isomorphism.

\paragraph{The last filling on the sphere.}
For full profinite groups, take \(n\ge4\) punctures and
keep three labels. In
\bookpage{1635}{(21.28), p.~1606} the normalizer quotient
for the surface with \(n\) punctures uses the moduli space
with \(n+1\) marks. Filling gives isomorphisms on these
quotients down to four punctures
\citep[Corollary~2.8(i)]{C5AHoshiMinamideMochizuki2022}.
The last map is the inclusion
\(\widehat{\mathrm{GT}}\hookrightarrow\widehat{\mathrm{GT}}_0\)
\citep[Theorems~2 and~4]{IVHS2000}. The arithmetic
quotients, by \bookpage{1637}{Theorem~21.18, p.~1608},
map by the identity of \(G_{\mathbb Q}\). Hence (27)
is equivalent for every \(n\ge4\) to surjectivity onto
the pentagon group in the action on the tripod. This holds
on the formal input of \citep[revision 2e2c0bfdd88e]{LMSectionLean}
discussed above. The comparison is due to
GPT-6.3 Astra (OpenAI, Codex, Ultra).

At three punctures the normalizer quotient is the larger
group. The character \(\Delta\) in
\bookpage{1280}{Proposition~16.61, p.~1251} vanishes on
the pentagon group and takes value one on the element of
multiplier one in \bookpage{1282}{Theorem~16.62, p.~1253}
\citep[Theorems~4.17 and~4.20]{LMGentleTwo}.
So (27) and the multiplier test on scan~341 fail there
independently of that input. In (9) on scan~399 the
arithmetic images give an exact sequence. Full normalizers
miss this element at the right. The row with question
marks fails in the middle by
\bookpage{1631}{(21.23), p.~1602}. Its element dies on
one filling and survives on another, so cannot be a point
push. It also rules out (28) at four punctures
\citep[B.5--6]{LMTeichPush}.

\paragraph{What can be seen with six marks.}
\label{par:comp-six}
The word on the one-holed torus can be compared before
choosing the conjugator between two lifts. In the braid
group on three strands write \(u,v\) for adjacent positive
half twists, \(c=(uv)^3\), and \(\rho\) for the Kummer
coordinate at two. For every \(F=(\lambda,f)\) in the full
profinite group one has
\[
\begin{aligned}
 f(u,v^2)&=v^{4\rho} f(u^2,v^2)u^{2\rho}c^{-\rho}\\
         &=v^{-4\rho} f(u,v^4)u^{-2\rho}c^\rho .
\end{aligned}
\]
Compare the arithmetic formula in
\citep[Theorem~2.2]{NS2000} and the modular formula of
Schneps with ChatGPT
\citep[Theorem~II.1, Lemma~II.2]{LMSchnepsClosed}.
In the book the lift is on \bookpage{1054}{p.~1025}.

On the sphere with marks \(0,1,\infty,t\) the involution
interchanging the first pair and the second pair fixes the
two roots of \(z^2-2tz+t=0\). Insert those roots as an
unordered pair. Forgetting them recovers the original point.
Forgetting \(1,t\) instead gives the orbifold coordinate
\((a+b)^2/(4ab)=t\) for the roots \(a,b\).
The puncture at \(1\) now gives a half twist \(d=u\), the
one at \(\infty\) a full twist \(e=v^2\). The cone point
at zero accounts for \((de)^2=1\) modulo the centre.

The section has image the centralizer of the involution
in the group fixing the first four marks individually.
Consequently the quotient sending \(u^2,v^2\) to \(d,e\)
induces the same outer action as restriction to
\(\langle d,e\rangle\). Comparing the two conjugators of
\(e^\lambda\) now gives \(f(d,e)=e^q f(d^2,e)d^p\).
Abelianizing first in that group and then in its pure
subgroup gives \(p=q\) even and
\((p/2,p)=(\rho,2\rho)\). Duality gives the second
expression. In the braid group the other factors have
exponent sums \(6\rho,-6\rho\), explaining both central
powers. Eliminating the middle word gives (IV).
At multiplier one and \(\rho=0\) the three words agree.
After arithmetic normalization the six moves of
\citep[Theorems~4--5]{C5AHatcherLochakSchneps2000}
reduce to the hexagon and pentagon. For point erasure compare
\citep[Lemma~16]{C5AH17RelationIV2026}. This gives an outer
extension for each element without using \((\mathrm{III}')\).
Choosing the arithmetic factor separately for each element
does not ensure compatibility with multiplication.
The quilt representation below uses both relations.

\paragraph{Two lifts in higher genus.}
Here is a related calculation where one can see the inner
ambiguity on every generator. The distinction between acting
on a single group and acting on the groupoid of markings is
already visible in \cite[\S2.2, pp.~194--196, especially p.~195]{CompSurvey}.
On a genus \(g\geq2\) surface
with one mark, compare the action \(L_F\) from the chain
of Lochak, Nakamura and Schneps
\citep[Theorem~2.1 and Figure~1, p.~13]{LMLNSNote},
\citep[(1.1)]{LMLNS}, with the action
\(Q_F\) from the standard decomposition into pants and
seams of Nakamura and Schneps
\citep[Theorems~1.3 and 11.2, Figures~11.1--2]{NS2000}.
Cap their last boundary with a marked disc. Match the twists
in order from the end opposite the mark, keeping their
handedness. A half turn of the drawing takes the extra
curve at the second hole to the lower of the two pants
curves there. Both twists have the power rule.

Use \(F=(\lambda,f)\in\widehat{\mathrm{GT}}\) and the
coefficient \(\rho\) of \cite[Definition~5.1]{NS2000}.
For this quilt construction both \((\mathrm{III}')\) and (IV) follow from
\cite[Theorems~1 and 20, Corollary~21]{C5AH17RelationIV2026}.
For the coefficient comparison and the projected relation IV
see \bookpage{1033}{Corollary~14.3, p.~1004}, and the formula
for arbitrary frame coordinate on \bookpage{1054}{p.~1025}.
For the two lifts below compare
\bookpage{1061}{Proposition~14.20, p.~1032}, and
\bookpage{1062}{(14.30), p.~1033}. The simultaneous conjugation
is due to GPT-6 Astra \citep[Proposition~29.1]{LMQuotientNovember}.

There are two quotients to keep apart. Wajnryb's
Theorems~1--2 \citep[pp.~407--409]{LMWajnryb} give
the chain and the extra twist as generators with one
boundary fixed pointwise. Marked filling is surjective
with kernel generated by the boundary twist. The generators
therefore suffice after filling too. In genus two, (A)
and (B) of \cite[Theorem~3.1]{LMLNS}, using the palindrome
in (1.1), still allow the boundary twist. Indeed they are
Wajnryb's (M1) and (M2), as the full-twist factorization
below shows. The quilt action respects filling since it
raises the boundary twist to \(\lambda\)
\citep[author p.~42]{NS2000}.

Write \(a_i\) for the \(2g\) chain twists and put
\[
  w_1=1,\quad w_i=(a_1\cdots a_{i-1})^i\ (i>1),\qquad
  E=\prod_{i\ {\rm even}}w_i,\quad O=\prod_{i\ {\rm odd}}w_i .
\]
Then, with conjugation by \(z\) meaning \(u\mapsto zuz^{-1}\),
\[
             Q_F=\operatorname{Inn}((OE^{-1})^{4\rho})L_F .
\]
Indeed \(w_i\) is the full twist on the first \(i\) strands.
It commutes with earlier chain twists by centrality and with
later ones by distance. The \(w_i\) commute. The full twist
factors as \(w_{i-1}y_i\), with \(y_i\) the last strand going
around the others,
\(a_{i-1}\cdots a_2a_1^2a_2\cdots a_{i-1}\) and \(y_2=a_1^2\).
The factor \(w_{i-1}\) commutes with \(y_i,a_i\).
In \(L_F(a_i)=f(a_i^2,y_i)a_i^\lambda f(y_i,a_i^2)\)
we can therefore replace \(y_i\) by \(w_i\), since both
exponent sums in \(f\) vanish. Only the \(i\)-th factor of
the conjugator can act, with exponent \(4\rho\) for odd
\(i\) and \(-4\rho\) for even \(i\), exactly as in
Theorem~11.2. Both actions raise \(a_1\) to \(\lambda\).
Also \(w_2=a_1^2\), each later even full twist is the
product of the two boundary twists of the corresponding
chain neighbourhood and each odd full twist squares to
a pants twist \citep[author p.~46]{NS2000}. The whole
conjugator consequently commutes with the extra twist,
which both actions raise to \(\lambda\). This checks all
generators of the completed group. In particular with
the extra twist denoted by \(d\), (M2) reads
\(w_5=d\,y_5\,d\), or \(w_4=d\,y_5\,d\,y_5^{-1}\),
which is (B).

One can now obtain the chain action directly from the quilt.
Put
\(Z_F=(OE^{-1})^{4\rho}\). The pants twists commute
and have the power rule, so \(Q_F(Z_G)=Z_G^\lambda\).
The cocycle law for \(\rho\)
\citep[Corollary~5.2]{NS2000} gives
\(Z_{FG}^{-1}=Z_F^{-1}Q_F(Z_G^{-1})\).
Hence \(\operatorname{Inn}(Z_F^{-1})Q_F\) is an action.
Forgetting the mark kills the spin map given by the
quotient of the twists on the last two cuffs of
Figure~1. These disjoint nonseparating curves bound
an annulus containing the mark. Their spin map normally
generates the kernel by \cite[pp.~461--462]{LMWajnryb},
since all such pairs are equivalent up to order. In the
completion take the closed normal closure, by considering
the finite quotients killing the spin map. Both lifts send
it to its \(\lambda\)-th power, so the comparison descends.

The outside product in the tangential formula
\cite[(3.2), author p.~12]{NS2000} is \(E\) alone.
For its Galois pair the correction from \(L_F\) is
\(E^{-4\rho}\), leaving \(O^{4\rho}\) to pass to \(Q_F\).
See also Nakamura \cite{CompGGANakamura}, cited in the
introduction there. This gives an answer for this marking
to Schneps's question \citep[\S3.2, p.~201]{CompSurvey}.
Use \(T_F=\operatorname{Inn}(E^{-4\rho(F)})L_F\) for every
\(F\). Since \(L_F(E)=E^\lambda\), the cocycle law above
gives an action. It descends on forgetting the mark and
recovers (3.2) on Galois pairs.

No fixed inner change of marking carries \(L\) to \(T\)
or to \(Q\). See the homology calculation following (14.30)
in the book. Take a cyclotomic-kernel element translating
the fifth root of two by one step, available since the
derived group of the splitting field is \(C_5\).
On the homology image modulo five both \(T\) and \(Q\)
then induce the identity. The first handle for \(L\)
has shear \(8\rho=3\bmod5\), which moves the lower
transvection. A fixed conjugation would preserve the
identity action. This test leaves \(T\) and \(Q\) together.

Equality of outer classes need not determine a class
in \(N(\Sigma)/\Sigma\).
Indeed the kernel of the map to \(\operatorname{Out}(\Sigma)\)
is \(\Sigma C(\Sigma)/\Sigma\). Divide a representative acting
by an inner automorphism by the element implementing it.
This is one distinction from the question in (27).

At multiplier one, forget point four on the five-point sphere.
For the doublings of Lochak and Schneps
\citep[(2), Theorem~2.1 and (8)]{LMTwist} set
\(D=F^{1,2}F^{12,3}\), \(D'=F^{2,3}F^{1,23}\),
\(Q=f(x_{12},x_{23})\). Composing from the right, the
product printed on the right of (8) acts on the kernel by
\(D(D')^{-1}=\operatorname{Inn}(Q^{-1})\).
For \(\operatorname{Inn}(Q)\) take \(D'D^{-1}\).
For the calculation with the half twists of
\cite[Lemma~7, author pp.~17--18]{C5ALochakSchneps1994}
see \bookpage{1040}{pp.~1011--1012}.

There is a further distinction between a loop and a path
joining two markings. For instance, write \(a,b\) for the
twists on the old and new curves of an elementary move.
Formula~(3) of
\cite[author p.~21]{C5AHatcherLochakSchneps2000} uses the
old curve first. On their domain, with multiplier one
and \(\rho=0\), the conjugating factors in chronological
order are \(f(a,b)^{-1}\) for the four-holed sphere and
\(f(a^2,b^2)^{-1}\) for the one-holed torus. The calculation
above is on generators at one marking. In the polygon
example of Lochak and Schneps
\citep[(2), p.~341 and (4), p.~344]{CompPtolemy}, the
diagonal move acquires a loop at its source. Composing
from the right gives \(\alpha_T f(x_{XY}^T,x_{YZ}^T)\).
Their Theorem~4 states the injection. The generator
calculation gives neither that assertion nor the
comparison on all sewing maps and contractions of
\cite[Definition~4.8 and Theorem~4.9]{LMBBR}.
For the parameters of the moves and the image of one
two-cut sewing see \bookpage{1461}{\S17.21.1, p.~1432}, and
\bookpage{1462}{Proposition~17.42, p.~1433}.

%% file: sections.tex
\section{Which changes of path identify two sections?}
\label{sec:comp-sections}

File~140-2, folio~199 and its verso (scans~393--394)
ask first about classes of liftings, then about the
elements of the kernel fixed by one lifting.
Write \(\pi_0\) for the discrete surface group retained by
the action and \(P=\widehat{\pi}_0\). The right-hand
column of the diagram has kernel \(P\) but still
specifies conjugacy by \(\pi_0\)
\cite[FP6--8]{LMLiftNotes}. To see the effect, fix
one splitting \(s\) over a finite group \(G\). Another
has the form \(c(g)s(g)\), with
\[
 c(gh)=c(g)\,s(g)c(h)s(g)^{-1}.
\]
In the right column \(c(g)\) may be in \(P\).
Conjugating by \(d\) replaces it by
\(d c(g)s(g)d^{-1}s(g)^{-1}\). The choice between
\(d\in\pi_0\) and \(d\in P\) matters already on a
sphere with three punctures.

Take the cyclic action generated by \(z\mapsto1/(1-z)\)
on the complement of \(0,1,\infty\). Use either fixed
point \(z^2-z+1=0\) for the base point, giving a
discrete section. The action cycles the three positive
peripheral classes, with their sum zero, in
\(P^{\rm ab}=\widehat{\mathbb Z}^{\,2}\).
It has no fixed vector there. Indeed its polynomial
is \(X^2+X+1\), and multiplication by three is injective.
Consequently any element centralizing the section has
zero image in \(P^{\rm ab}\) if it lies in \(P\).
Two conjugators in \(P\) giving sections conjugate by
\(\pi_0\) must then have abelianizations differing by
a vector of \(\mathbb Z^2\). Indeed if \(u,v\) are
the conjugators and \(d\in\pi_0\) carries the first
section to the second, \(v^{-1}du\) centralizes
the original section. This leaves uncountably
many classes even among conjugates of the one section.
Only countably many discrete splittings exist. Thus
the map with the conjugating groups as written cannot
be onto. Conjugation by \(P\) identifies this entire
family. For a faithful finite action by isometries of
an oriented complete hyperbolic surface of finite area,
the latter comparison is bijective
\cite[D.2--4]{LMFiniteActions}. Compare
\bookpage{1341}{Theorem~17.10, p.~1312}, with the literal
reading of the second column on \bookpage{1344}{p.~1315}. The last step in applying
the finite subgroup comparison is important. If a
conjugator carries the completed section into the discrete
extension, multiply it on the left by the inverse of a
discrete lift of its label. This still gives a discrete
image and now the conjugator belongs to \(P\).
In the reverse comparison a discrete conjugator between
section images can be corrected by the element of the
target section with the same label. The corrected
conjugator belongs to \(\pi_0\).

The question of rigidity concerns \(C_P(s(G))\)
itself. An element acting on the extension and
preserving the class of \(s\) can be adjusted by
a kernel element to preserve the labelled section.
Two such adjustments differ by an element of this
centralizer. This explains the connection with
canonical lifting over the \emph{open} stabilizer
on the verso \cite[FP9--13]{LMLiftNotes}.

\paragraph{Can one discard the discrete group?}
\label{par:comp-pants}
At the opening of \S31 (scan~391) the action is
assumed positive. Work now in the outer automorphism
group of the full profinite surface group and require
that the conjugacy classes of the closed subgroups
generated by the puncture loops be permuted. For three
punctures on the sphere, abelianization shows that the
three exponents on the oriented loops are equal, since
their sum gives the only relation between the classes
in homology. We call an action positive when the common
exponent is one for each element. For a finite subgroup
one can test this at two even without an invariant
discrete group. We use here the sign theorem of
\cite[D.34, D.36, D.41--42]{LMFiniteActions},
\cite[C.15--16, C.23]{LMSuccessor}. It says that for
each element the exponent is the same sign at every
prime (\bookpage{1742}{Theorem~21.78, p.~1713}).

Consider the three-cycle in this assertion. Write
\(x,y,z\) for the loops in cyclic order, with
\(xyz=1\), and suppose the outer element has order
three. Its common exponent \(\lambda\) satisfies
\(\lambda^3=1\). If a coordinate differs from one,
it reduces at some \(q\equiv1\bmod3\) to a primitive
cube root \(\zeta\). Indeed \(\mathbb Z_3^\times\)
has no element of order three and the other reduction
kernels are pro-\(q\). In the cyclic cover with
monodromies \((\zeta,1,\zeta^2)\) in the additive
group of \(\mathbb F_q\), the action on the deck
quotient is identity since
\(\zeta(1,\zeta^2,\zeta)=(\zeta,1,\zeta^2)\).
There is a lift of order three to automorphisms
of the rank-two group by the index criterion of
\cite[Theorem~1.2]{LMJardenIndex}. Otherwise the
pullback extension would be torsion-free with an
open free subgroup of index three, which would
have to divide \(2-1\).

Fill all three circles upstairs. The genus is
\((q-1)/2\). Before filling, the two-loop graph
gives one regular representation and a trivial
line in homology over \(\mathbb Q_3\). The three
fixed boundary classes with their one relation
remove two trivial lines. Thus a generator of the
deck group acts on \(\mathbb Q_3[X]/\Phi_q(X)\)
by \(X\). Its commutant is this same algebra,
a product of unramified fields. None contains a
primitive cube root of unity, since translating
\(\Phi_3\) by one gives an Eisenstein polynomial
over each field. The lift commutes with the deck
group on homology, so acts trivially there.

The decisive input of \cite[C.15]{LMSuccessor} is
that integral \(3\)-adic homology detects actual
automorphisms of order three of the full closed
surface group in this genus
(\bookpage{1744}{Theorem~21.81, p.~1715}). Hence the filled
action is identity. Yet on the relative fundamental
class its scalar is \(\lambda\), by taking the sum
of the oriented circles as boundary. Capping sends
that class to the closed fundamental class. This
excludes the proposed coordinate.

\paragraph{Why the covering has to be specified.}
\label{par:comp-pants-down}
In the double cover with monodromies \(0,1,1\) the
first circle splits and the other two have degree
two. Write \(A_0=x,\ A_1=yxy^{-1},\ B=y^2,\ D=z^2\).
In this marking the deck transformation exchanges
the first two punctures, fixes the others and is
represented by conjugation by \(y\). Any commuting
peripheral outer involution with permutation
\((A_0\,A_1)(B\,D)\) descends to
an involution exchanging the last two punctures
downstairs \cite[D.37]{LMFiniteActions}. For the full
correspondence with negative dyadic multiplier see
\bookpage{1748}{Proposition~21.82, p.~1719}. Indeed
the preimage of the deck group in the extension of
the four-group is precisely the original free group
on \(x,y\). The exponents on the last two loops
descend because an element whose square is
\(z^{2\lambda}\) lies in its centralizer, the group
generated topologically by \(z\), and multiplication
by two is injective on \(\widehat{\mathbb Z}\).

Thus a four-puncture involution of mixed signs
with that permutation cannot commute with a deck map
of this kind.

\paragraph{Can a different positive transposition commute?}
Consider Haran's extension
\cite[pp.~350--352]{LMHaranFree} with the peripheral
classes of \cite[D.29, D.40]{LMFiniteActions}.
Let \(\epsilon\) be negative at three and positive
elsewhere, let \(\kappa\) be one at two and zero
elsewhere, and put \(\lambda=-\epsilon\).
The extension has the profinite presentation
\[
 E=\langle a,p,t\mid tlt^{-1}=l^\epsilon,\quad
                      t^2=l^\kappa\rangle,\qquad l=ap .
\]
The even subgroup for the parity of \(t\) is free
on \(l,a,b=tat^{-1}\). Indeed on this free group
the substitution \(l\mapsto l^\epsilon,\ a\mapsto b,\
b\mapsto l^\kappa a l^{-\kappa}\) fixes \(l^\kappa\)
and squares to conjugation by it. Thus the two cosets
multiply consistently and give the displayed group.

To see the four loops, take first the free group on
\(l,a,d\), with loops \(a,p,d,d^{-1}l^{-1}\).
The two triples beginning with \(l^{-1},a\) and
\(l,d\) are markings of the three-punctured sphere.
Choose an element of the absolute Galois group of
\(\mathbb Q\) with cyclotomic character \(\lambda\).
It acts on the three puncture classes by this power,
by its action on roots of local parameters. Thus
there is an isomorphism \(\tau\) between the two
free factors of rank two taking \(l\) to \(l^\epsilon\)
exactly and \(a,p\) to conjugates of
\(d^\lambda,(d^{-1}l^{-1})^\lambda\).
Conjugate the isomorphism on the target to achieve
the first equality. Set \(b=\tau(a)\), a change of
basis since \(l^\epsilon,b\) generate the second
factor freely. The substitution above now acts by
\(\tau\) on the first factor and by \(\tau^{-1}\)
followed by conjugation by \(l^\kappa\) on the second.
Thus its outer class exchanges the first and third
loops and the second and fourth, with exponent
\(\lambda\).

Any commuting single transposition must exchange
exactly one of those two pairs. A lift to automorphisms
normalizes the preimage of our outer involution group.
That preimage is \(E\) acting by conjugation, since
the free group has trivial centre and the outer
involution is nonidentity. In \(E\) the last two
loops are conjugate to \(a^\lambda,p^\lambda\).
A positive transposition would therefore induce an
automorphism of \(E\) raising one of the classes of
\(a,p\) to \(\lambda\) and fixing the other.

Let \(C\) be the class of \(z\mapsto1/(2-z)\)
in \(\operatorname{PSL}_2(\mathbb F_{11})\).
There are \(10200\) homomorphisms taking
\((a,p)\) into \(C\times C\), but only \(4920\)
taking it into \(C^{-1}\times C\). For the obstruction and the trace
calculation see \bookpage{1750}{Theorem~21.83, p.~1721}, and
\bookpage{1751}{(21.160), p.~1722}. Here is a way to reproduce
the integers directly. Enumerate the matrices
of determinant one over this field, identifying a
matrix with its negative. For \(r=0,1,2,3,4,5,9\)
take \(M_r=\left(\begin{smallmatrix}0&1\\-1&r\end{smallmatrix}\right)\).
The eight classes of \(L\) with representatives
\(M_r\) and the identity have sizes
\(55,110,60,132,132,110,60,1\). Conjugate each
representative by all \(660\) elements, retaining
distinct outputs. In particular \(C=[M_2]\) and
\(C^{-1}=[M_9]\). Count the choices for \(T\),
the image of \(t\), and the ordered pairs
\((A,P)\) for which \(AP\) lies in the column class.
\[
 \begin{array}{c|rrrrrrrr}
 L &0&1&2&3&4&5&9&I\\ \hline
 TLT^{-1}=L^{221},\ T^2=L^{165}&0&6&1&1&1&0&1&56\\
 C\times C&0&1320&120&660&660&0&840&0\\
 C^{-1}\times C&660&0&120&660&660&1320&120&60
 \end{array}
\]
Indeed the element orders \(2,3,11,5,5,6,11,1\)
give exponent \(330\), modulo which \(\epsilon=221\)
and \(\kappa=165\). The first row counts choices
for one given product, so taking its scalar product
with each of the last two rows gives the two counts.
They are symmetric in the class arguments because
\(AP\) and \(PA\) are conjugate. Precomposition by
the proposed automorphism would equate the counts,
since \(\lambda=-1\bmod11\). This excludes every such
transposition, including one moving the separating
loop of the construction. The mixed signs put this
example outside the hypotheses on scan~391.

\paragraph{The other marking in rank two.}
On the once-punctured torus the distinction between an
invariant discrete group and a purely profinite action
can be tested before choosing a lift. An integral
matrix of order dividing three has determinant one.
Now let \(F=\widehat F(x,y)\) and consider an order-three
outer action preserving the conjugacy class of the
subgroup generated by \(xyx^{-1}y^{-1}\). Suppose its
determinant has a nonidentity component \(\omega\)
at a prime \(q\ne3\). For any labelled generator \(s\)
of a section, the calculation of
\cite[D.71 and D.73]{LMFiniteActions}, proved in
\bookpage{1731}{Theorem~21.73, p.~1702}, gives, after
a change of basis preserving the commutator,
\[
 F\longrightarrow\mathbb Z_q\rtimes_\omega C_3,\qquad
 x\mapsto(0,1),\qquad y\mapsto(1,0).
\]
Here the generator of \(C_3\) acts by multiplication
by \(\omega\). The decisive assertion is that
\(C_F(s)\) maps onto the rotations modulo \(q\)
and into the rotations over \(\mathbb Z_q\). The proof
counts section classes on the degree-\(3q\) cover,
using restriction to normalizers
\cite[Theorem~2, \S1.1]{LMKochZal}.

Thus one gets compatible fixed elements at every
precision. Indeed the compact image contains a unit
and hence the additive group it topologically generates,
all of \(\mathbb Z_q\). If \(h\) maps to \(1\), the map
\(b\mapsto h^{e_q b}\), with exponent \(b\) at \(q\)
and zero at every other prime, splits this surjection.
A fixed element of one finite quotient alone would not
give this conclusion. Existence of an action with this
determinant remains open in the comparison
\cite[C.24 and C.26]{LMSuccessor}. It would lie outside
the discrete hypothesis of folio~199.

\paragraph{Why the square of a fourth-order lift matters.}
\label{par:comp-quartic}
On the same punctured torus every outer action of order
four preserving the peripheral subgroup up to conjugacy
has determinant one
\cite[D.68--70]{LMFiniteActions},
\cite[C.20--22]{LMSuccessor}. See
\bookpage{1740}{Theorem~21.77, p.~1711}. Here is the point at
which the comparison with order three changes.

A negative determinant at an odd prime \(q\) would give
a dihedral quotient of order \(2q\), fixed pointwise by
an order-four lift \(s\). In adapted generators \(x,y\)
the reflection is the image of \(x\) and a rotation \(r\)
is the image of \(y\). Thus the commutator maps to
\(r^{-2}\), with two orbits of size \(q\) on the sheets.
The cover has two punctures and Euler characteristic
\(-2q\), hence genus \(q\). The section calculation in
\cite[C.21]{LMSuccessor} concerns \(s^2\). Its fixed
group in \(F\) maps onto the rotations. On integral
dyadic characters of the cover, \(s^2\) fixes the
kernel of the rotation average \(e\) pointwise.
This last conclusion uses the cup square calculated
with a lift modulo four. Identity modulo two alone
would allow negation.

Fill the punctures. Both peripheral evaluations vanish
on the kernel of \(e\), since the rotations preserve
each oriented puncture. Thus on the filled surface
the same fixed summand has rank \(2q-2\). On the
remaining two characters the square acts by negation.
For the surface pairing one has
\[
 \langle e\theta,\psi\rangle
   =q^{-1}\sum_{i=0}^{q-1}\langle\theta,r^{-i}\psi\rangle
   =\langle\theta,e\psi\rangle .
\]
Since \(q\) is odd this is an integral orthogonal
splitting. Both summands are unimodular, so two fixed
integral characters pair to a unit. But for an involution
of a closed pro-\(2\) surface group acting nontrivially
on integral homology, the pairing of fixed integral
characters is even \cite[C.22]{LMSuccessor}. This gives
the contradiction. The other coordinates available
before this test were already positive at two and signs
at every odd prime \cite[C.19]{LMSuccessor}.

In the cubic comparison one instead has three paired
handles permuted cyclically. If \(a_i,b_i\) are the
paired basis elements, then the two invariant sums
pair to \(\sum_{i,j}\delta_{ij}=3\)
\cite[C.24]{LMSuccessor}. Thus the corresponding
divisibility test at three is satisfied. Neither the
determinant calculation nor this example identifies
a profinite action up to conjugacy.

%% file: weights.tex
\section{Which conditions come from arithmetic?}
\label{sec:comp-weights}

Just before \S41 on folio~315, Grothendieck asks how much
of the congruence behaviour of the Galois action could be
forced by a formalism of profinite groups. The question
after the heading asks for further necessary conditions
on an automorphism coming from that action
\cite[notes~6 and~9--11]{LMNecessaryNotes}. It makes
a difference whether we look at a word, a matrix, or the
first term of a word. We explain one case in which testing
the first term gives a complete answer to a linear question.

Let \(F\) be the free pro-\(\ell\) group on \(X,Y\)
and write \(\Gamma_i\) for its lower central series.
The class of \(Z=(XY)^{-1}\) in degree one is \(z=-x-y\).
When the cyclotomic character is one at \(\ell\), normalize
the action by
\[
  X\longmapsto X,\qquad Y\longmapsto f^{-1}Yf,\qquad
  f\in\Gamma_2 .
\]
If \(f\) starts in degree \(n\), with symbol \(\psi\),
the first displacements of the two generators are
\(0,[y,\psi]\) in degree \(n+1\). Passing to an outer
action retains this information. Indeed an inner displacement
with first value zero comes from a homogeneous Lie element
commuting with \(x\). In the associative expansion comparison
with multiplication by \(x\) on the other side leaves only
powers of \(x\). None belongs to the free Lie algebra in
degree \(n>1\). The same argument for \(y\) then recovers
\(\psi\). See \cite[B.g1--2]{LMLoops}.

The linear equations on \(\psi\) are the two cycles, the
special identity and the pentagon. For the last two see
\cite[(5.17)--(5.20) and Proposition~5.7]{C5ADrinfeld1991}.
In reading brackets, take account of the product order.
Drinfeld's (4.11) has word \(f_2 A_2(f_1)\), with \(A_2\)
the substitution of the second pair. Composing the first
substitution after the second gives \(f_1 A_1(f_2)\).
The bracket of the latter convention is the negative of
(5.21). This distinction disappears modulo two.

Over \(\mathbb Q_\ell\) the arithmetic symbols span the
entire space of solutions in each weight
(\bookpage{1590}{Theorem~20.11, p.~1561}). Indeed the
filtration tests triviality of the outer action modulo
\(\Gamma_{n+1}\) \cite[(2) and Theorem~8.4]{C5AHainMatsumoto2003}.
The first displacement above shows that its positive
quotients inject by the word symbol. By Brown's Deligne--Ihara
theorem \cite[Conjecture~1 and the deduction from
Theorem~2.1]{BrownDeligneIhara2019} their rational dimensions
count the Hall words on one generator in each odd weight
from three on. For the equations themselves the count
is the same \cite[Theorem~1.1]{LMOpenAIDD}. One can also
see this from the reduction and group lifts discussed
\hyperref[par:comp-pentagon]{above}. The integral kernel
of the linear equations is saturated since the target is
torsion-free. Its reduction injects and contains the whole
Hall basis furnished by the group symbols. Thus the rational
rank equals the dimension modulo two. For instance, in
weight eight a linear test needs only the bracket in
weights three and five.

Return now to the lower row \(c,d\) of the matrix on scans
119--120, at the end of \S42. One of the tests there is
that \(c^2+cd+d^2\) be a profinite unit. Given a particular
matrix \(\lambda_0\) congruent to the identity modulo two,
can one lift it and realize the equation on the word
\(\lambda\rho(\lambda)^{-1}\) with the prescribed exponent?
See \cite[R16--18]{LMLiftQuestion} for the uncertainty
about the letter naming the lift in the final question.
Spanning a rational vector space of first terms gives
neither this prescribed residue nor the sequence of
compatible higher terms. And passing first to the quotient
on scan~55 would kill two generators of orders dividing
two and three in every characteristic-zero unipotent
realization. The order of the operations matters.

\paragraph{A finite test in which only the conjugation moves the tree.}
\phantomsection\label{par:comp-seven}
The two trees of \cite[\S7(A), pp.~53--54]{LMBetreZvonkin}
have black degrees \(3,2,2\), white degrees \(2,2,1,1,1\)
and a single face. From the trivalent vertex the three
arms have lengths \(1,1,5\) or \(1,3,3\). Thus two edges
or just one go directly from it to a leaf. Let \(a,b\)
be the two permutations, \(T=\operatorname{supp}(a^2)\),
\(L=\operatorname{Fix}(b)\). The number is \(|T\cap L|\).
For the calculation with the two marked permutations see
\bookpage{1564}{\S20.1.2, pp.~1535--1536}.

Take a cyclotomic multiplier congruent to \(13\) modulo
\(42\). Since \(a,b\) have orders six and two, raising both
to this power changes neither. Nevertheless it exchanges the
trees. Indeed their polynomials, with the triple zero at
zero and the midpoint of the two double zeros at one, are
multiples of \(t^3(t^2-2t+d)^2\) with
\(d=(34\pm6\sqrt{21})/7\). The normalization excludes an
affine isomorphism between them. The multiplier fixes
\(\sqrt{-3}=\zeta_3-\zeta_3^{-1}\) and negates
\(\sqrt{-7}=\eta-\bar\eta\) for
\(\eta=\zeta_7+\zeta_7^2+\zeta_7^4\), since it is
\(1\) modulo three and \(-1\) modulo seven.
It negates their product as well.

The pullback calculation in
\cite[Criterion~2.4 and Proposition~3.1]{LMSchnepsTiwari}
therefore tells us something specific about the image
\(h\) of the conjugating word. In the actual pair
\(a,h^{-1}bh\), the count becomes
\[
             |hT\cap L|=3-|T\cap L| .
\]
This change is visible on the unpointed cover itself.
It occurs even though the orbit is abelian.

%% file: infinity.tex
\section{Which group does infinity recover?}
\label{sec:comp-infinity}

There is another reason to keep the automorphisms in a
covering problem. Turn to the \emph{Esquisse d'un programme},
\S2, file~119. The sentence begins on PDF~9 and continues
on PDF~10, lines~7--17. The other copy has it on PDF~85--86.
For the English text see Leila Schneps and Pierre Lochak's
translation \citep[original pp.~6--7, online PDF p.~7]{LMEsquisseEnglish}.
Grothendieck asks whether the usual Teichmüller group can
already be found near the missing divisor of singular curves
when \(3g-3+n\geq3\). The words specifying the group make
a difference even with no marks.

\paragraph{Keep the symmetries.}
Use hyperbolic surfaces, so \(2g-2+n>0\). Upstairs in
Teichmüller space, require some essential simple closed
geodesic to have length less than \(\epsilon\). Downstairs
these open sets are cofinal at infinity by Mumford compactness.
Cover the upstairs set by specifying which curve is short.
Intersecting curves cannot both be short, for small \(\epsilon\).
For a disjoint system extend it to a pants decomposition.
The length restrictions are intervals in Fenchel--Nielsen
coordinates, and the twists remain arbitrary real numbers.
Thus the nonempty intersections are contractible. The nerve
is the complex of curves, unchanged as the bound decreases.

By Harer's theorem the complex is simply connected in
the range asked about
\citep[Chapter~4, Theorem~4.1]{LMHarerModuli}.
In the orbifold quotient, paths from a base point to its
translates retain the translating element. For each element
there is exactly one such path up to homotopy relative to the
ends. This gives the full mapping class group, or the pure
one for labelled marks, with the inclusion inducing the same
identification for every smaller bound
\citep[pp.~147--149]{LMLochakEnd}. For the corresponding
boundary of the real oriented blowup compare
\bookpage{1427}{Theorem~17.35, p.~1398}.
This proves the topological comparison independently of the
proposed covering by \(3g-5+n\) affine open sets.

\paragraph{Forget the symmetries.}
In an ordinary quotient a path to a fixed point followed by
the translate of its reverse projects to a null loop. Which
symmetries have fixed points near infinity? For the unmarked
coarse space González Díez and Lochak obtain trivial groups
at infinity above genus two and a group of order five in
genus two \citep[Theorem and \S3]{LMCoarseEnd}. Indeed,
Igusa \citep[\S3, pp.~181--182]{LMIgusaSiegel} gives the quotient
\(\mathbb C^3/C_5\), with a primitive fifth root acting
on the three coordinates with weights \(1,2,3\).
The whole contracts to the origin. Outside any ball the
action is free and the sphere \(S^5\) upstairs is simply
connected. Hence the group at infinity is \(C_5\) and its
map into the group of the whole space kills every element.
This calculation makes no choice of generator.
For the comparison with the orbifold see
\bookpage{1429}{\S17.16.8, p.~1400}.
This is a different question from the one on typescript
page~7.